%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{d72babe4b612a54692959cb3218a8e9b23c31d74d137f88753382dbb3703211f}

\newcommand{\N}{\mathbb N}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\Fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\rng}[1]{N_{#1}}
\newcommand{\fs}{\mathcal F}
\newcommand{\lay}[1]{\mathcal L_{#1}}
\newcommand{\ivl}[2]{[#1,#2]}
\newcommand{\ind}[1]{[#1]}
\DeclareMathOperator{\isqrt}{isqrt}
\newcommand{\Prt}{\Pi}
\newcommand{\Hp}{H}

\newcommand{\shad}[2]{\partial_{#1}#2}
\newcommand{\pre}[2]{p_{#1}(#2)}
\newcommand{\rc}[1]{F_{#1}}
\newcommand{\slk}[1]{s_{#1}}
\newcommand{\ext}[1]{E(#1)}
\newcommand{\up}[1]{U(#1)}
\newcommand{\upq}[1]{V(#1)}

\newcommand{\free}{\ast}
\newcommand{\runs}[1]{P_{#1}}
\newcommand{\adv}[1]{A_{#1}}
\newcommand{\cnt}{C}
\newcommand{\wt}{\operatorname{acc}}

\newcommand{\upat}[1]{E_{#1}}
\newcommand{\col}[1]{C_{#1}}
\newcommand{\fib}[2]{#1[#2]}
\newcommand{\sel}[1]{S_{#1}}
\newcommand{\fixd}[1]{J_{#1}}
\newcommand{\cls}[1]{\Gamma_{#1}}
\newcommand{\Ivl}{I}

\newcommand{\lQ}{Q}
\newcommand{\Dopt}{D}
\DeclareMathOperator{\sdepth}{sdepth}
\newcommand{\Ver}[2]{I_{#1,#2}}

\title{Prefix counts and finite automata for interval partitions of the Boolean lattice}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Prefix counts and automata for interval partitions}

\hypersetup{
  pdftitle={Prefix counts and finite automata for interval partitions of the Boolean lattice},
  pdfauthor={Yifeng Li},
  pdfsubject={For 1 <= d <= n let D(n,d) be the largest q such that the subsets of \{0,...,n-1\} with at least d elements can be partitioned into intervals [L,U] with |L| >= d and |U| >= q, and put r = floor((n-d)/(d+1)) and T = d+r. Keller, Shen, Streib and Young state, as the squarefree form of a theorem of Herzog, Vladoiu and Zheng, that D(n,d) is the Stanley depth of the squarefree Veronese ideal I(n,d), and conjecture that it equals T. A count of the two lowest ranks gives D(n,d) <= T. We construct upper ends from rounded prefix counts and prove that admissible sets lying in each other's upper ends are comparable; selection by increasing size then gives D(n,d) = T when n <= d\textasciicircum 2+5d+2, and D(n,d) >= floor(2 sqrt(n+1)) - 2 for every n. Finite automata whose numbers of runs are verified for every length give D(n,d) = T for d <= 3. A construction on residue classes, with a selection that is stable inside its own intervals, gives D(n,d) >= floor(n/(d+3)) + floor((d-1)/2) and d(T-D(n,d)) <= 5r+2d, so that 1-D(n,d)/T <= 5/d. The results are formalised in Lean 4.},
  pdfkeywords={interval partitions, Boolean lattice, Stanley depth, squarefree Veronese ideals, finite automata, formal verification}
}

\appto\biburlsetup{}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For $1\le d\le n$ let $\Dopt(n,d)$ be the largest $q$ such that the subsets of
$\{0,\dots,n-1\}$ with at least $d$ elements can be partitioned into intervals
$\ivl LU=\{S:L\subseteq S\subseteq U\}$ with $\card L\ge d$ and $\card U\ge q$, and put
$r=\fl{(n-d)/(d+1)}$ and $T=d+r$. Keller, Shen, Streib and Young state, as the
squarefree form of a theorem of Herzog, Vl\u{a}doiu and Zheng, that $\Dopt(n,d)$ is the Stanley
depth of the squarefree Veronese ideal $\Ver nd$, and conjecture that it equals $T$. A count
of the two lowest ranks gives $\Dopt(n,d)\le T$. We construct upper ends from rounded prefix counts
and prove that admissible sets lying in each other's upper ends are comparable; selection by
increasing size then gives $\Dopt(n,d)=T$ when $n\le d^2+5d+2$, and $\Dopt(n,d)\ge\fl{2\sqrt{n+1}}-2$
for every $n$.
Finite automata whose numbers of runs are verified for every length give
$\Dopt(n,d)=T$ for $d\le3$. A construction on residue classes, with a selection that is stable
inside its own intervals, gives $\Dopt(n,d)\ge\fl{n/(d+3)}+\fl{(d-1)/2}$ and
$d\,(T-\Dopt(n,d))\le5r+2d$, so that $1-\Dopt(n,d)/T\le5/d$. The results are formalised in
Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Notation and the interval problem}\label{sec:defs}

\input{sections/defs}

\input{sections/layers}

\section{Upper ends from prefix counts}\label{sec:upper}

\input{sections/upper}

\section{Comparability, selection and the exceptional rank}\label{sec:selection}

\input{sections/selection}

\section{Intervals read from words}\label{sec:words}

\input{sections/words}

\section{Counting the outputs for every length}\label{sec:counting}

\input{sections/counting}

\section{The three certificates and the last point}\label{sec:certificates}

\input{sections/certificates}

\section{Upper ends with varying targets}\label{sec:schedules}

\input{sections/schedules}

\section{Selection on colours}\label{sec:colours}

\input{sections/colours}

\section{Combining intervals inside the colour classes}\label{sec:combining}

\input{sections/combining}

\section{Counting the available points in a coloured interval}\label{sec:estimates}

\input{sections/estimates}

\section{Optimising the schedule}\label{sec:optimise}

\input{sections/linear}

\input{sections/scaled}

\section{Open questions}\label{sec:open}

For which $d\ge4$ are there a correct automaton and a counting machine that satisfy the hypotheses
of \cref{prop:counting}(b)?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. A path such as \texttt{B0029/Statements/Main.lean} denotes the file
\path{batches/B0029/B0029/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, and the names in it
are relative to the namespace \texttt{B0029}. A path such as \texttt{P0029/Theorems.lean} denotes
the file \path{papers/P0029/lean/P0029/Theorems.lean} of \cite{li2026math}, and the names in it are
relative to the namespace \texttt{P0029}. The Lake project \texttt{papers/P0029/lean} requires
Mathlib and batch \texttt{B0029} at that commit. A declaration marked private is a private
declaration of the file named with it. The automata and counting machines of \cref{lem:finite} are
the integer tables of \path{B0029/Words/One.lean}, \path{B0029/Words/Two.lean} and
\path{B0029/Words/Three/Data.lean}, read by \path{B0029/Words/Table.lean}, and its finite
verification consists of the theorems proved by kernel computation through \path{of_every} and
\path{window} of \path{B0029/Words/Table.lean} in \path{B0029/Words/One.lean},
\path{B0029/Words/Two.lean} and the files \path{B0029/Words/Three/Safe*.lean} and
\path{B0029/Words/Three/Consistent*.lean}, which \path{B0029/Words/Three.lean} collects;
the row of \cref{lem:finite} lists the theorems that collect them.

\input{leanmap}

\end{document}

%% file: sections/intro.tex
Let $n$ and $d$ be natural numbers. The sets $S\subseteq\rng n=\{0,\dots,n-1\}$ with $\card S\ge d$
form the ranks $d,d+1,\dots,n$ of the Boolean lattice of $\rng n$. This paper studies partitions of
these sets into intervals $\ivl LU=\{S:L\subseteq S\subseteq U\}$ and asks how large the smallest
top $\card U$ of such a partition can be. For $q\in\N$ a $q$-partition for $n$ and $d$
(\cref{def:partition}) is a finite set $P$ of pairs $(L,U)$ of subsets of $\rng n$ with
$d\le\card L$, $L\subseteq U$ and $q\le\card U$ for every pair, such that every $S\subseteq\rng n$
with $\card S\ge d$ satisfies $L\subseteq S\subseteq U$ for exactly one pair of $P$; we write
$\Prt(n,d,q,P)$ for this property and $\Hp(n,d,q)$ for the existence of such a $P$. Put
\[
r=r(n,d)=\Fl{\frac{n\tm d}{d+1}},\qquad T=T(n,d)=d+r
\]
(\cref{def:partition}), where $\tm$ is truncated subtraction and $\fl{\cdot}$ the quotient in $\N$.

For $1\le d\le n$, Keller, Shen, Streib and Young state, as the squarefree form of a theorem of
Herzog, Vl\u{a}doiu and Zheng, that the largest $q$ with $\Hp(n,d,q)$ is the Stanley depth of the
squarefree Veronese ideal $\Ver nd$, the ideal of the polynomial ring in $n$ variables generated by
the squarefree monomials of degree $d$, and they conjecture that this Stanley depth is $T$ for all
$1\le d\le n$; these statements and the earlier work on them are reported with their places in
\cref{sec:intro-earlier}.

\subsection{Main results}\label{sec:intro-results}

For $1\le d\le n$ the upper bound is $T$. We attain it throughout the quadratic range
$n\le d^2+5d+2$ and in the degrees $d\le3$, and give three general lower bounds: one linear in $n$
at fixed $d$, one within relative error $5/d$ of $T$ uniformly in $n$, and one of square-root order
that does not depend on $d$.

\begin{theorem}\label{thm:main}
The following hold for all natural numbers $n$ and $d$, with $r=r(n,d)$ and $T=T(n,d)$.
\begin{enumerate}[label=(\alph*)]
\item If $d\le n$, then every $q\in\N$ with $\Hp(n,d,q)$ satisfies $q\le T$.
\item If $1\le d$, $d\le n$ and $n\le d^2+5d+2$, then $\Hp(n,d,T)$.
\item If $1\le d$, $d\le3$ and $d\le n$, then $\Hp(n,d,T)$.
\item If $1\le d$ and $d\le n$, then $\Hp\bigl(n,d,\fl{n/(d+3)}+\fl{(d\tm1)/2}\bigr)$.
\item If $1\le d$ and $d\le n$, then there is $q\in\N$ with $d\,(T\tm q)\le5r+2d$ and
$\Hp(n,d,q)$.
\item If $1\le d$, then $\Hp\bigl(n,d,\isqrt(4(n+1))\tm2\bigr)$.
\end{enumerate}
\end{theorem}

Here $\isqrt(s)$ is the largest $z\in\N$ with $z^2\le s$, so that the number in part (f) is
$\fl{2\sqrt{n+1}}-2$.
Part (a) is \cref{prop:ceiling}(a), parts (b) and (f) are
\cref{prop:targets}(d) and (e), part (c) is proved in \cref{sec:certificates}, part (d) is
\cref{prop:rounded}(iii) and part (e) is \cref{prop:approx}. For $1\le d\le2$ and every $n$,
part (e) holds with $q=0$: $\Hp(n,d,0)$, and $d\,(T\tm0)\le5r+2d$.

\begin{remark}\label{def:optimum}
If $n<d$, then $\Hp(n,d,q)$ holds for every $q$ and the empty set is the only $P$ with
$\Prt(n,d,q,P)$, while $\Hp(n,0,q)$ and $\Hp(n,n,q)$ each hold exactly when $q\le n$. If
$\Hp(n,d,q)$ and $s\le q$, then $\Hp(n,d,s)$, so the $q$ with $\Hp(n,d,q)$ form an initial segment
of $\N$. When $d\le n$ this initial segment is nonempty and bounded. Let $\Dopt(n,d)$ be its supremum
in $\N$, where a set that is not bounded above has supremum $0$. Let $d\le n$, and write $\Dopt=\Dopt(n,d)$ and $T=T(n,d)$.
\begin{enumerate}[label=(\alph*)]
\item $\Hp(n,d,\Dopt)$, and every $q\in\N$ with $\Hp(n,d,q)$ satisfies $q\le\Dopt$.
\item For every $q\in\N$, $\Hp(n,d,q)$ holds if and only if $q\le\Dopt$.
\item $\Dopt\le T$.
\item If $1\le d$ and either $d\le3$ or $n\le d^2+5d+2$, then $\Dopt=T$, and for every $q\in\N$,
$\Hp(n,d,q)$ holds if and only if $q\le T$.
\item If $1\le d$, then
\[
\Dopt\ge d,\qquad \Dopt\ge\isqrt(4(n+1))\tm2,\qquad \Dopt\ge\Fl{\frac n{d+3}}+\Fl{\frac{d\tm1}2}.
\]
\end{enumerate}
\end{remark}

\begin{proof}
If $n<d$, no subset of $\rng n$ has $d$ elements, so the empty set satisfies both conditions of
\cref{def:partition}, and a pair $(L,U)$ of a $q$-partition would have $d\le\card L\le\card U\le n$.
For $d=0$ and $d=n$ the bound $q\le n$ is part (a) of \cref{thm:main}, since $T(n,0)=T(n,n)=n$;
conversely, the single pair $(\emptyset,\rng n)$, respectively $(\rng n,\rng n)$, is a $q$-partition
for every $q\le n$. If $\Prt(n,d,q,P)$ and $s\le q$, then $\Prt(n,d,s,P)$, since only the condition
$q\le\card U$ involves $q$. The segment contains $0$: for $d=0$ by the case just treated, and for
$d\ge1$ by weakening part (f) of \cref{thm:main}. For $d\le n$ it is bounded above by $T$ by part
(a). Hence its supremum $\Dopt$ belongs to it and bounds it, which is (a), and (b) follows from (a)
and weakening. Part (c) is part (a) of \cref{thm:main} applied to $q=\Dopt$. For (d), parts (c) and
(b) of \cref{thm:main} give $\Hp(n,d,T)$ in the two cases, so $T\le\Dopt$ by (a), and $\Dopt=T$ by
(c); the equivalence is then (b). For (e), the second and third numbers $q$ satisfy $\Hp(n,d,q)$ by
parts (f) and (d) of \cref{thm:main}, so $q\le\Dopt$ by (b). For the bound $d$: if $d\le3$, then
$\Dopt=T\ge d$ by (d); if $d\ge4$, the case $k=0$ of \cref{prop:scaled}(iv) gives $\Hp(n,d,d)$.
\end{proof}

The bounds of the abstract on $T-\Dopt$ and $\Dopt/T$ are the following consequence of part (e)
of \cref{thm:main}; the ratios are real numbers.

\begin{corollary}\label{cor:uniform}
Let $n,d\in\N$ with $1\le d\le n$, and put $r=r(n,d)$, $T=T(n,d)$ and $\Dopt=\Dopt(n,d)$. Then
$d\,(T\tm\Dopt)\le5r+2d$ and
\[
0\le1-\frac{\Dopt}T\le\frac{5r+2d}{dT}\le\frac5d ,
\]
and for every real $\varepsilon>0$ there is $d_0\in\N$ with $d_0\ge1$ such that
$\bigl\lvert\Dopt(n,d)/T(n,d)-1\bigr\rvert<\varepsilon$ for all $n,d\in\N$ with $d_0\le d\le n$.
\end{corollary}

\begin{proof}
Part (e) of \cref{thm:main} gives $q$ with $\Hp(n,d,q)$ and $d(T\tm q)\le5r+2d$, and $q\le\Dopt\le T$
by \cref{def:optimum}(a) and (c); hence $d(T-\Dopt)\le5r+2d$ and $1-\Dopt/T\ge0$. Dividing by
$dT>0$ gives the middle inequality, and $5r+2d\le5T$ gives the last. The limit follows, since $5/d<\varepsilon$ for $d>5/\varepsilon$.
\end{proof}

\subsection{Earlier work}\label{sec:intro-earlier}

In this subsection $K$ is a field, $\Ver nd$ is the ideal of $K[x_1,\dots,x_n]$ generated by the
squarefree monomials of degree $d$, and $s(n,d)=\sdepth\Ver nd$ is its Stanley depth, for
$1\le d\le n$; the statements are those of the cited works, at the places given.

\paragraph{The interval interpretation.} Herzog, Vl\u{a}doiu and Zheng associate with monomial
ideals $J\subset I$ and a vector $g$ dominating their generators a finite poset of exponent
vectors, show that every partition of it into intervals gives a Stanley decomposition of $I/J$
whose depth is the least number of coordinates at which the top of an interval reaches $g$
\cite[Theorem~2.1, pp.~6--7]{HVZ2009}, and show that the Stanley depth of $I/J$ is the largest depth
obtained in this way \cite[Corollary~2.5, p.~11]{HVZ2009}. Keller, Shen, Streib and Young state the
squarefree case used here: $s(n,d)$ is the largest value of the least top size over the partitions
of the subsets of $[n]$ of size at least $d$ into intervals \cite[Section~2, pp.~2--3]{KSSY2011}.
In the notation of this paper, with the points numbered from $0$, they state that $s(n,d)$ is the
largest $q$ with $\Hp(n,d,q)$.

\paragraph{Bounds and the conjecture.} Cimpoea\c{s} proves $d\le s(n,d)\le d+(n-d)/(d+1)$
\cite[Theorem~1.1(2), p.~2]{Cimpoeas2009v1} \cite[p.~68]{Cimpoeas2013} and $s(n,d)=d+1$ for
$2d+1\le n\le3d$ \cite[Corollary~1.5, p.~3]{Cimpoeas2009v1}, and conjectures, for $d\le n/2$, the
equality $s(n,d)=d+(n-d)/(d+1)$ in the preprint \cite[Conjecture~1.6, p.~3]{Cimpoeas2009v1} and
$s(n,d)=d+\fl{(n-d)/(d+1)}$ in the journal version \cite[Conjecture~1.6, p.~70]{Cimpoeas2013}.
Keller, Shen, Streib and Young prove the upper bound $s(n,d)\le T(n,d)$
\cite[Lemma~2.2, p.~3]{KSSY2011}, prove $s(n,d)=T(n,d)$ for $1\le d\le n<5d+4$ and
$d+3\le s(n,d)\le T(n,d)$ for $n\ge5d+4$ \cite[Theorem~1.1, p.~2]{KSSY2011}, and conjecture
$s(n,d)=T(n,d)$ for all $1\le d\le n$ \cite[Conjecture~2.4, p.~3]{KSSY2011}. For $d=1$, Bir\'o,
Howard, Keller, Trotter and Young give an interval partition of the nonempty subsets of $[n]$ in
which every top has at least $n/2$ elements \cite[Theorem~1.1, p.~476]{BHKTY2010} and prove that the
maximal ideal of $K[x_1,\dots,x_n]$ has Stanley depth $\lceil n/2\rceil$
\cite[Theorem~2.2, p.~477]{BHKTY2010}. Ge, Lin and Shen prove, with
$B=(d+1)\fl{(1+\sqrt{5+4d})/2}+2d$, that $s(n,d)=T(n,d)$ for $1\le d\le n\le B$ and that
$\fl{(d+\sqrt{d^2+4(n+1)})/2}\le s(n,d)\le T(n,d)$ for $n>B$ in the third arXiv version
\cite[Theorem~1.2, p.~2]{GLS2012}. Chen expresses doubt that $s(n,d)=T(n,d)$ holds throughout
$n\ge5d+4$, records that $\Ver{14}2$ has Hilbert depth $6$, and asks whether $\Ver{14}2$ has a
Stanley decomposition of depth $6$ \cite[Remark~3.5, p.~23]{Chen2014}. Eriksson proves
$s(n,d)=T(n,d)$ for $1\le d\le n<6d+5$ and $d+4\le s(n,d)\le T(n,d)$ for $n\ge6d+5$
\cite[Theorem~1.3, lines~147--163]{Eriksson2026}, and, as a corollary, $s(n,2)=6$ for
$14\le n\le16$ and $s(n,3)=7$ for $19\le n\le22$, which answers Chen's question
\cite[Corollary~1.4, lines~147--163]{Eriksson2026}. On the rays $n=(d+1)k+d$ with $d\ge1$ and
$k\ge3$ he proves
\[
\min\Bigl(d+k,\ \Fl{\frac{d+2+\sqrt{d^2+4(n-1)}}2}\Bigr)\le s(n,d)\le d+k
\]
and the equality $s(n,d)=d+k$ under $d\ge\binom{k-1}2$, and he reports the corresponding sufficient
condition of Ge, Lin and Shen as $d\ge k^2-k-1$ for $k\ge4$
\cite[Theorem~1.1 and Corollary~1.2, lines~101--122]{Eriksson2026}. Pomirleanu states
$s(n,d)=d+\fl{(n-d)/(d+1)}$ for every field $K$ and all $1\le d\le n$
\cite[Statement, lines~43--46]{Pomirleanu2026}.

\paragraph{Adjacent problems.} Ge, Lin and Wang prove that the Hilbert depth of $\Ver nd$ equals
$T(n,d)$ \cite[Theorem~1.2(2), p.~2]{GLW2011}; Hilbert depth is a different invariant. Dong and Mao
prove that for $\ell,j\ge0$ and $n\ge(\ell+1)j+\ell$ the largest number of pairwise disjoint
intervals with bottoms of size $\ell$ and tops of size $\ell+j$ in the subsets of $[n]$ is
$\binom n\ell$ \cite[Theorem~1.2, p.~2]{DongMao2026}, and they note that their main theorem is
implied by results of Keller, Shen, Streib and Young and of Ge, Lin and Shen
\cite[p.~1]{DongMao2026}.

\paragraph{Comparison.} Part (a) of \cref{thm:main} is the interval form of the upper bounds of
Cimpoea\c{s} and of Keller, Shen, Streib and Young reported above; it is proved here by counting
the sets of the two lowest ranks (\cref{prop:ceiling}). With part (a), parts (b) and (c) give the
interval form of the conjecture of Keller, Shen, Streib and Young, and of the conjecture of
Cimpoea\c{s} in its journal version on its domain $d\le n/2$, for every $n\le d^2+5d+2$ and, when $d\le3$, for every $n$; the range of
part (b) is quadratic in $d$. On the rays $n=(d+1)k+d$ the condition $n\le d^2+5d+2$ of part (b) is
the condition $k\le d+2$.
In degree one, part (c) gives, as does the theorem of Bir\'o, Howard, Keller, Trotter and Young
reported above, an interval partition of the nonempty subsets in which every top has at least
$\fl{(n+1)/2}$ elements, since $T(n,1)=\fl{(n+1)/2}$ for $n\ge1$; here it is obtained
from a finite automaton.
In degree two, the case $n=14$ of part (c), $\Hp(14,2,6)$, is the interval form of an
affirmative answer to Chen's question, which Eriksson gives. The extension from one residue class of $n$
to all $n$ in degree three (\cref{lem:lifting}) splits off the last point, an induction of the type
of Keller, Shen, Streib and Young \cite[Lemmas~2.5 and~2.6, pp.~3--4]{KSSY2011}. For $1\le d\le n$
and $d\le q\le T(n,d)$, \cref{cor:packing} gives pairwise disjoint intervals $\ivl A{W(A)}$, one
for each $A\subseteq\rng n$ with $\card A=d$, with tops of size $q$: intervals of the kind counted
by Dong and Mao, with $\ell=d$ and $j=q-d$. For $d\le n$ and $d\le q$ the condition $q\le T(n,d)$
is equivalent to $(d+1)(q-d)+d\le n$, their hypothesis $n\ge(\ell+1)j+\ell$.

\subsection{Outline of the proof}\label{sec:intro-outline}

\Cref{sec:defs} fixes the notation. The proof uses three constructions.

\paragraph{Intervals across the ranks.} \Cref{sec:layers} counts the up-shadows of the sets of
$\lay d$ in their tops and proves part (a) (\cref{prop:ceiling}). \Cref{sec:upper} attaches to a set
$A$ of size $a$ and a target $q$ an upper end $\up A$: with $c=n-q$, the prefix count
$\pre Ax=\card{A\cap\rng x}$ is rounded to $\rc{c,a}(i)=i+\fl{ci/a}$, and $\up A$ adds to $A$ the
points outside $A$ at which the resulting slack $\slk A$ reaches its running maximum and comes
within $q-a$ of its maximum up to $n$. For $A\subseteq\rng n$ with $0<a\le q\le n$, the
construction gives an upper end of size $q$ (\cref{prop:available}). Comparing the rounded counts of two sets $A$ and $B$ at the first point where they differ and at
the next point where they differ in the opposite direction gives strict inequalities
(\cref{lem:prefix,lem:strict}). Among sets with $0<a<q$, call $A$ admissible if
$a(q-a)\le n-q$. From these inequalities, \cref{sec:selection} proves that two admissible sets
that lie in each other's upper ends are comparable (\cref{lem:comparability}). Selecting the sets by increasing size, and discarding those that lie in
the interval of a smaller selected set, gives a $q$-partition whenever every size $d\le a<q$ is
admissible, with one exception: at the size $d+1$ in the case $n-d=(q-d)(d+1)$ the intervals of
the $d$-sets already cover the whole rank (\cref{lem:saturation}), so that no set of this rank is
selected (\cref{prop:criterion}). For $q=T$ the condition holds when $n\le d^2+5d+2$, and for $q$
of square-root size for every $n$; this proves parts (b) and (f) (\cref{prop:targets}).

\paragraph{Automata.} \Cref{sec:words} encodes an interval of $\rng n$ as a ternary word over the
labels $0$, $1$ and $\free$ (the forbidden, mandatory and free labels), read from the point $n-1$
down to $0$, and produces intervals from the runs of a finite automaton on the binary word of a set
$X$. A
local condition on the steps of the automaton makes every output an interval of the required kind
that contains $X$ (\cref{lem:sound}), and $\Hp(n,d,T)$ follows once every set of size at least $d$
has exactly one run (\cref{prop:conversion}). \Cref{sec:counting} reduces this condition for every
length to finitely many tests on a counting machine with an optional time coordinate, which tracks
the list of states of the runs, with repetitions, up to permutation: an ordinary certificate covers
all $n$ (\cref{prop:counting}(a)), and a periodic one, whose rows carry a time modulo $d+1$, covers
the lengths with $n\bmod(d+1)=d$ (\cref{prop:counting}(b)). \Cref{sec:certificates} gives the
automata and counting machines of degrees one, two and three with their finite verification
(\cref{lem:finite}), extends degree three from the lengths $n\equiv3\pmod4$ to all $n$ by
splitting off the last point (\cref{lem:lifting}), and proves part (c).

\paragraph{Colour classes.} For large $n$ the points are coloured by their residues modulo a number
$p$, and upper ends are assigned to sets of colours, with a target that depends on the number of
colours through a schedule; \cref{sec:schedules} proves the comparability of \cref{lem:comparability}
for such varying targets (\cref{prop:colour-comparability}). \Cref{sec:colours} selects a set of
colours for every input and shows that, for each fixed $A\subseteq\rng p$, among inputs
representing every colour of $A$, the selection tests at $A$ and its predecessors are determined by
the input on fewer than $d$ classes (\cref{lem:few-classes}). \Cref{sec:combining} keeps the input
unchanged on the classes of such a determining set, uses the degree-one partition of part (c) of
\cref{thm:main} inside the other selected classes and the whole class for the added colours, and shows that the resulting intervals form a partition, because the selection
does not change inside its own interval (\cref{prop:stability}). \Cref{sec:estimates} bounds the
tops (\cref{prop:two-estimates}); \cref{sec:linear} applies this to a schedule of modulus
$\fl{(d+1)(d+3)/2}$ and proves part (d) (\cref{prop:rounded}), and \cref{sec:scaled} applies it to a
family of schedules with a free parameter and proves part (e) (\cref{prop:approx}). \Cref{sec:open}
states an open question.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0029}{\texttt{B0029}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:main} is the result
\texttt{R0070}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0029/lean}{\texttt{papers/P0029/lean}} of
\cite{li2026math}, which builds on that batch. \Cref{app:lean} lists the declarations of every
numbered statement.

%% file: sections/defs.tex
This section fixes the conventions of the paper, defines the interval problem and compares the layers of
sizes $d$ and $d+1$. All further definitions are made where they are used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$, and every variable of the paper denotes a natural number, a
finite subset of $\N$ or a finite set of ordered pairs of finite subsets of $\N$, unless another
range is stated. We write $\fs$ for the set of finite subsets of $\N$ and, for $n\in\N$,
\[
\rng n=\{i\in\N:i<n\}=\{0,1,\dots,n-1\}.
\]
The cardinality of a finite set $A$ is $\card A$, and we write $a=\card A$ and $b=\card B$ for
finite sets $A,B$.
For $x,y\in\N$ we write $x\tm y=\max(x-y,0)$ for truncated subtraction and $\fl{x/y}$ for the
quotient of $x$ by $y$ in $\N$, with $\fl{x/0}=0$. Where $y\le x$ is evident we write $x-y$, and
differences that arise when terms of an inequality are rearranged are ordinary differences of
integers. For $s\in\N$, $\isqrt(s)$ is the largest $z\in\N$ with $z^2\le s$; for $m\in\N$ one has
$\isqrt(4m)=\fl{2\sqrt m}$.
For a condition $E$ we write $\ind E$ for the number that is $1$ if
$E$ holds and $0$ otherwise.

\subsection{Interval partitions above a rank}\label{sec:partitions}

\begin{definition}\label{def:partition}
An \emph{interval} is an ordered pair $(L,U)$ of finite subsets of $\N$, with \emph{bottom} $L$
and \emph{top} $U$; a finite set $X\subseteq\N$ \emph{lies in} it, written $X\in\ivl LU$, if
$L\subseteq X$ and $X\subseteq U$. For $n,a\in\N$ the \emph{layer} $\lay a$ is the set of the
subsets $A\subseteq\rng n$ with $\card A=a$ (it depends on $n$, which is fixed wherever it is
used), and for finite sets $A,U\subseteq\N$ the \emph{up-shadow} of $A$ in $U$ is
$\shad UA=\{A\cup\{x\}:x\in U\setminus A\}$.

Let $n,d,q\in\N$ and let $P$ be a finite set of ordered pairs $(L,U)$ of finite subsets of $\N$.
We write $\Prt(n,d,q,P)$, and call $P$ a \emph{$q$-partition} for $n$ and $d$, if the following two
conditions hold.
\begin{enumerate}[label=(\roman*)]
\item Every pair $(L,U)\in P$ satisfies $d\le\card L$, $L\subseteq U$, $U\subseteq\rng n$ and
$q\le\card U$.
\item For every finite set $S\subseteq\rng n$ with $d\le\card S$ there is exactly one pair
$(L,U)\in P$ with $L\subseteq S$ and $S\subseteq U$.
\end{enumerate}
We write $\Hp(n,d,q)$ if there is a finite set $P$ of such pairs with $\Prt(n,d,q,P)$. Finally,
for $n,d\in\N$,
\[
r(n,d)=\Fl{\frac{n\tm d}{d+1}},\qquad T(n,d)=d+r(n,d)=d+\Fl{\frac{n\tm d}{d+1}}.
\]
\end{definition}

A $q$-partition requires $q\le\card U$ at every top $U$; the tops need not all have the same size,
and since $P$ is a set, a pair occurs in it at most once. Where $n$ and $d$ are fixed we write $r$
and $T$.

%% file: sections/layers.tex
\subsection{The first two layers}\label{sec:layers}

We compare the layers $\lay d$ and $\lay{d+1}$. Every set of $\lay d$ is the bottom of its own
pair in a $q$-partition, and the sets of size $d+1$ in the intervals of these pairs are distinct;
counting them gives the upper bound of part~(a) of \cref{thm:main} and, when $d+1$ divides $n-d$,
the structure of the partitions that attain it. The same count, run with the upper ends of
\cref{sec:upper}, gives \cref{lem:saturation}.

\begin{proposition}\label{prop:ceiling}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $n,d,q\in\N$ with $d\le n$ and $\Hp(n,d,q)$. Then $q\le T(n,d)$.
\item Let $n,d,q,s\in\N$ with $\Hp(n,d,q)$ and $s\le q$. Then $\Hp(n,d,s)$.
\item Let $n,d,r\in\N$ with $n=d+(d+1)r$, and let $P$ be a finite set of pairs with
$\Prt(n,d,d+r,P)$. Then (i) every $(L,U)\in P$ with $\card L=d$ satisfies $\card U=d+r$, and
(ii) every $X\subseteq\rng n$ with $\card X=d+1$ lies in $\ivl LU$ for some $(L,U)\in P$ with
$\card L=d$.
\item Let $n,d,r,s\in\N$ with $n=d+(d+1)r+s$, let $P$ be a finite set of pairs with
$\Prt(n,d,d+r,P)$, and let $A\mapsto U(A)$ be a map on the finite subsets of $\N$ with
$(A,U(A))\in P$ for every $A\in\lay d$. Let $N$ be the number of the $X\in\lay{d+1}$ for which no
$A\in\lay d$ satisfies $A\subseteq X\subseteq U(A)$. Then
\[
(d+1)\Bigl(\sum_{A\in\lay d}\bigl(\card{U(A)}\tm(d+r)\bigr)+N\Bigr)=s\binom nd.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(b) Let $\Prt(n,d,q,P)$. The same $P$ satisfies $\Prt(n,d,s,P)$: condition~(ii) of
\cref{def:partition} does not involve $q$, and in condition~(i) $s\le q\le\card U$ for every
$(L,U)\in P$.

For (a), (c) and (d) we use three facts on layers and up-shadows. For all $n,a\in\N$,
$\card{\lay a}=\binom na$, since $\card{\rng n}=n$. Let $A\subseteq U$ be finite subsets of $\N$.
Every $X=A\cup\{x\}$ with $x\in U\setminus A$ satisfies $A\subseteq X$, $X\subseteq U$ and
$\card X=\card A+1$. The map $x\mapsto A\cup\{x\}$ is injective on $U\setminus A$, since
$A\cup\{x\}=A\cup\{y\}$ and $x\notin A$ give $x=y$; hence $\card{\shad UA}=\card U-\card A$.

Let $P$ be a finite set of pairs with $\Prt(n,d,q,P)$, and let $A\in\lay d$. By condition~(ii)
applied to $S=A$ there is $(B,U)\in P$ with $B\subseteq A\subseteq U$; by condition~(i),
$d\le\card B$, so $B=A$. Choose for every $A\in\lay d$ such a set $U_A$; thus $(A,U_A)\in P$,
$A\subseteq U_A\subseteq\rng n$ and $q\le\card{U_A}$. By the uniqueness in condition~(ii) applied to
$S=A$, the pair $(A,U_A)$ is the only pair of $P$ with bottom $A$.

Every $X\in\shad{U_A}A$ satisfies $A\subseteq X\subseteq U_A\subseteq\rng n$ and $\card X=d+1$, so
it lies in $\lay{d+1}$. The sets $\shad{U_A}A$, $A\in\lay d$, are pairwise disjoint: if
$X\in\shad{U_A}A\cap\shad{U_B}B$, then the pairs $(A,U_A)$ and $(B,U_B)$ of $P$ both have $X$ in
their intervals, so they are equal by the uniqueness in condition~(ii), and $A=B$. Since
$\card{\shad{U_A}A}=\card{U_A}-d\ge q\tm d$, we obtain
\[
\binom nd(q\tm d)\le\sum_{A\in\lay d}\card{\shad{U_A}A}
=\Bigl\lvert\bigcup_{A\in\lay d}\shad{U_A}A\Bigr\rvert\le\card{\lay{d+1}}=\binom n{d+1}.
\]

(a) Multiplying this count by $d+1$ and using $\binom n{d+1}(d+1)=\binom nd(n-d)$
gives $\binom nd(q\tm d)(d+1)\le\binom nd(n-d)$. Since $d\le n$, $\binom nd>0$, and cancelling
gives $(q\tm d)(d+1)\le n-d$, that is, $q\tm d\le\fl{(n-d)/(d+1)}$. Hence
$q\le d+(q\tm d)\le T(n,d)$.

(c) Here $q=d+r$ and $n-d=(d+1)r$, so $\binom n{d+1}(d+1)=\binom nd(d+1)r$ and
$\binom n{d+1}=r\binom nd$. The two ends of the count are therefore equal, and
since every summand is at least $r$, every summand equals $r$ and the union of the up-shadows is
$\lay{d+1}$. For (i), a pair $(L,U)\in P$ with $\card L=d$ has $L\in\lay d$, so it is the pair
$(L,U_L)$, and $\card U-d=\card{\shad{U_L}L}=r$. For (ii), $X\in\lay{d+1}$ lies in
$\shad{U_A}A$ for some $A\in\lay d$, and then $A\subseteq X\subseteq U_A$ with $(A,U_A)\in P$.

(d) Here $q=d+r$, and $U(A)=U_A$ for $A\in\lay d$, since $(A,U_A)$ is the only pair of $P$ with
bottom $A$. An $X\in\lay{d+1}$ satisfies $A\subseteq X\subseteq U_A$ exactly when
$X\in\shad{U_A}A$, so the union of the up-shadows has $\binom n{d+1}-N$ elements, and the
disjointness shown above gives
$\sum_{A\in\lay d}(\card{U_A}-d)+N=\binom n{d+1}$. Multiplying by $d+1$ and using
$(d+1)\binom n{d+1}=\binom nd(n-d)=\binom nd\bigl((d+1)r+s\bigr)$ and
$\card{U_A}-d=(\card{U_A}-(d+r))+r$, where $\card{U_A}\ge d+r$, we obtain the identity after
cancelling $(d+1)r\binom nd$.
\end{proof}

Part~(a) is part~(a) of \cref{thm:main}. Part~(b) lowers a target to any smaller one; it is used in
\cref{sec:linear} and \cref{sec:scaled}.

%% file: sections/upper.tex
This section attaches to every finite set $A$ an upper end $\up A\supseteq A$, depending on $n$ and
a target $q$, and shows that $\card{\up A}\ge q$ whenever $0<\card A\le q\le n$ and
$A\subseteq\rng n$ (\cref{prop:available}). The upper end is read from the prefix counts of $A$,
rounded by a factor that depends only on $\card A$. The comparisons of prefix counts and of rounded
counts in \cref{lem:prefix,lem:rounded,lem:strict} are the input of \cref{lem:comparability};
\cref{sec:schedules} uses them again with targets that vary with the size.

\subsection{Prefix counts}\label{sec:upper-prefix}

\begin{definition}\label{def:prefix}
For a finite set $A\subseteq\N$ and $x\in\N$ the \emph{prefix count} of $A$ at $x$ is
\[
\pre Ax=\card{A\cap\rng x}=\card{\{i\in A:i<x\}}.
\]
\end{definition}

\begin{lemma}\label{lem:prefix}
Let $A,B\subseteq\N$ be finite and $x,y\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\pre Ax\le\card A$.
\item $\pre A{x+1}=\pre Ax+\ind{x\in A}$.
\item If $x\le y$, then $\pre Ay=\pre Ax+\card{\{i\in A:x\le i<y\}}$.
\item If every $i\in A$ with $i<x$ lies in $B$ and every $i\in B$ with $i<x$ lies in $A$, then
$\pre Ax=\pre Bx$.
\item If $x\in A\setminus B$, $x<y$, and every $i\in B$ with $x\le i<y$ lies in $A$, then
$\pre Bx\le\pre By$ and $\pre Ax+(\pre By-\pre Bx)<\pre Ay$.
\item If $x\in A\setminus B$, $\card A\le\card B$, and every $i\in B$ with $x\le i$ lies in $A$,
then $\pre Ax+(\card B-\card A)<\pre Bx$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) to (d) follow from $A\cap\rng x\subseteq A$, from the decomposition of
$A\cap\rng{y}$ into $A\cap\rng x$ and $\{i\in A:x\le i<y\}$ for $x\le y$ (with $y=x+1$ for (b)),
and from $A\cap\rng x=B\cap\rng x$ under the hypothesis of (d).

(e) Put $A'=\{i\in A:x\le i<y\}$ and $B'=\{i\in B:x\le i<y\}$. By hypothesis $B'\subseteq A'$, and
$x\in A'\setminus B'$, so $\card{B'}<\card{A'}$. By (c), $\pre By=\pre Bx+\card{B'}$ and
$\pre Ay=\pre Ax+\card{A'}$, which gives both assertions.

(f) Put $A'=\{i\in A:x\le i\}$ and $B'=\{i\in B:x\le i\}$. As in (e), $\card{B'}<\card{A'}$, and
$\card A=\pre Ax+\card{A'}$, $\card B=\pre Bx+\card{B'}$ give
$\pre Bx=\card B-\card{B'}>\card B-\card A+\pre Ax$.
\end{proof}

\subsection{Rounded counts}\label{sec:upper-rounded}

\begin{definition}\label{def:rounded}
For $c,a,i\in\N$ the \emph{rounded count} is
\[
\rc{c,a}(i)=i+\fl{\frac{ci}a}.
\]
Where $c$ is fixed we write $\rc a$ for $\rc{c,a}$.
\end{definition}

\begin{lemma}\label{lem:rounded}
Let $a,b,c,g,i,j,x,y\in\N$ and let $A\subseteq\N$ be finite.
\begin{enumerate}[label=(\alph*)]
\item If $x\le y$, then $\rc{c,a}(x)\le\rc{c,a}(y)$.
\item $\rc{c,\card A}(\pre Ax)\le\card A+c$.
\item $\rc{c,a}(i)+\rc{c,a}(j)\le\rc{c,a}(i+j)$.
\item If $0<b$, then $\rc{c,b}(i+j)\le\rc{c,b}(i)+\rc{c,b}(j)+1$.
\item If $0<a\le b$, then $\rc{c,b}(i)\le\rc{c,a}(i)$.
\item If $0<a$ and $ag\le c$, then $\rc{c,a}(i)+g+1\le\rc{c,a}(i+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) holds because $x\mapsto\fl{cx/a}$ is nondecreasing, and (e) because
$\fl{ci/b}\le\fl{ci/a}$ for $0<a\le b$. For (b) put $a=\card A$; by \cref{lem:prefix}(a) and (a),
$\rc{c,a}(\pre Ax)\le\rc{c,a}(a)$, which is $0$ if $a=0$ and $a+c$ if $a>0$.

(c) and (d) For $u,v,e\in\N$ with $e>0$,
$\fl{(u+v)/e}=\fl{u/e}+\fl{v/e}+\ind{e\le(u\bmod e)+(v\bmod e)}$, and the last term is $0$ or
$1$; for $e=0$ all three quotients are $0$. With $u=ci$, $v=cj$ and $e=a$ this gives (c), and with
$e=b$ it gives (d).

(f) From $ag\le c$ and $a>0$ we get $g\le\fl{c/a}$, so $\rc{c,a}(1)\ge g+1$, and (c) gives
$\rc{c,a}(i+1)\ge\rc{c,a}(i)+\rc{c,a}(1)$.
\end{proof}

\begin{lemma}\label{lem:strict}
Let $a,b,c,g,i,j,u,v\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Suppose $0<a\le b$, $ag\le c$, $j\le v$, $i+(v-j)<u$, $0<g$, and either $a<b$ or both $a=b$
and $i=j$. Then
\[
\rc{c,a}(i)+\rc{c,b}(v)+\bigl(g\tm(b-a)\bigr)<\rc{c,a}(u)+\rc{c,b}(j).
\]
\item Suppose $0<a\le b$, $bg\le c$, $i\le a$ and $i+(b-a)<j$. Then
\[
\rc{c,a}(i)+(b-a)+g<\rc{c,b}(j).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose first $a<b$, and put $t=v-j$. By \cref{lem:rounded}(a), (f) and (c),
\[
\rc{c,a}(u)\ge\rc{c,a}(i+t+1)\ge\rc{c,a}(i+t)+g+1\ge\rc{c,a}(i)+\rc{c,a}(t)+g+1.
\]
Since $v=j+t$ and $b>0$, \cref{lem:rounded}(d) and (e) give
\[
\rc{c,b}(v)\le\rc{c,b}(j)+\rc{c,b}(t)+1\le\rc{c,b}(j)+\rc{c,a}(t)+1.
\]
As $b-a\ge1$ and $g\ge1$, we have $g\tm(b-a)\le g-1$, and the two displays give
\[
\rc{c,a}(i)+\rc{c,b}(v)+\bigl(g\tm(b-a)\bigr)\le\rc{c,a}(i)+\rc{c,b}(j)+\rc{c,a}(t)+g
<\rc{c,a}(u)+\rc{c,b}(j).
\]
Suppose now $a=b$ and $i=j$. Then $g\tm(b-a)=g$, and $i+(v-j)=v$, so $v+1\le u$. By
\cref{lem:rounded}(f) and (a), $\rc{c,a}(v)+g+1\le\rc{c,a}(v+1)\le\rc{c,a}(u)$, and adding
$\rc{c,a}(i)=\rc{c,b}(j)$ to both sides gives the assertion.

(b) Put $z=\fl{ci/a}$ and $h=b-a$. Since $i\le a$, $z\le\fl{ca/a}=c$. Hence
\[
zb=za+zh\le ci+ch=c(i+h),
\]
using $za\le ci$, so $z\le\fl{c(i+h)/b}$ and
$\rc{c,a}(i)+h=i+h+z\le\rc{c,b}(i+h)$. As $b>0$ and $bg\le c$, \cref{lem:rounded}(f) and (a) give
$\rc{c,b}(i+h)+g+1\le\rc{c,b}(i+h+1)\le\rc{c,b}(j)$, since $i+h+1\le j$. Together,
$\rc{c,a}(i)+h+g+1\le\rc{c,b}(j)$.
\end{proof}

\subsection{Upper ends}\label{sec:upper-ends}

\begin{definition}\label{def:upper-end}
Let $n,q\in\N$, put $c=n\tm q$, and let $A\subseteq\N$ be finite with $a=\card A$. The \emph{slack}
of $A$ is the function
\[
\slk A(x)=(n+x)\tm\rc{c,a}\bigl(\pre Ax\bigr)\qquad(x\in\N).
\]
The \emph{extension} $\ext A$ is the set of the $x\in\rng n$ with $x\notin A$ such that
\[
\slk A(y)\le\slk A(x)\quad\text{for all }y\le x,\qquad
\slk A(y)\le\slk A(x)+(q\tm a)\quad\text{for all }y\le n,
\]
and the \emph{upper end} of $A$ is $\up A=A\cup\ext A$. The slack, the extension and the upper end
depend on $n$ and $q$, which are fixed in each statement where they are used.
\end{definition}

For $a\le q\le n$, \cref{prop:available}(c), (d) and (e) below show that
$\slk A(x)=n+x-\rc{c,a}(\pre Ax)$, so that $\slk A(0)=n$, that the slack rises by at most one at
each point outside $A$ and does not rise at a point of $A$, and that for $0<a$ and
$A\subseteq\rng n$ it ends at $\slk A(n)=n+(q-a)$. A point $x\notin A$ of $\rng n$ lies in
$\ext A$ when $\slk A(x)$ is the largest of the values $\slk A(0),\dots,\slk A(x)$ and is at least
the largest of the values $\slk A(0),\dots,\slk A(n)$ minus $q-a$. The proof of
\cref{prop:available}(f) finds such a point at each of the $q-a$ values below the maximum and shows that there are no
others, which gives $\card{\up A}=q$.

For $n=(\ell+1)r+\ell$ and a set $Y$ of $\ell$ points, Dong and Mao give the elements $v\notin Y$
at which $Y\cup\{v\}$ has what they call its nice position as the first indices at which the partial
sums of the weights $-r$ on $Y$ and $1$ off $Y$ reach the last $r$ values up to their maximum
\cite[Lemma~2.3, (2.5)]{DongMao2026}.

\begin{proposition}\label{prop:available}
Let $n,q\in\N$, let $A\subseteq\N$ be finite, $a=\card A$ and $c=n\tm q$.
\begin{enumerate}[label=(\alph*)]
\item $A\subseteq\up A$.
\item If $A\subseteq\rng n$, then $\up A\subseteq\rng n$.
\item If $a\le q\le n$, then $\slk A(x)+\rc{c,a}(\pre Ax)=n+x$ for every $x\in\N$.
\item If $A\subseteq\rng n$, $0<a$ and $a\le q\le n$, then $\slk A(n)=n+(q-a)$.
\item If $a\le q\le n$, then $\slk A(x+1)\le\slk A(x)+\ind{x\notin A}$ for every $x\in\N$.
\item If $A\subseteq\rng n$, $0<a$ and $a\le q\le n$, then $\card{\ext A}=q-a$ and
$\card{\up A}=q$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) and (b) hold because $\up A=A\cup\ext A$ and $\ext A\subseteq\rng n$.

(c) By \cref{lem:rounded}(b), $\rc{c,a}(\pre Ax)\le a+c=a+(n-q)\le n\le n+x$, so the truncated
difference defining $\slk A(x)$ is an ordinary one.

(d) Since $A\subseteq\rng n$, $\pre An=a$, and since $a>0$, $\rc{c,a}(a)=a+c=a+n-q$. By (c),
$\slk A(n)=2n-(a+n-q)=n+(q-a)$.

(e) By (c) at $x$ and $x+1$,
$\slk A(x+1)-\slk A(x)=1-\bigl(\rc{c,a}(\pre A{x+1})-\rc{c,a}(\pre Ax)\bigr)$. If $x\in A$, then
$\pre A{x+1}=\pre Ax+1$ by \cref{lem:prefix}(b), and
$\rc{c,a}(\pre Ax+1)\ge\rc{c,a}(\pre Ax)+1$ by the definition, since $\fl{ci/a}$ does not
decrease from $i=\pre Ax$ to $i+1$; hence
$\slk A(x+1)\le\slk A(x)$. If $x\notin A$, then $\pre A{x+1}=\pre Ax$ and
$\slk A(x+1)=\slk A(x)+1$.

(f) Write $s=\slk A$ and $g=q-a$, and let $M=\max\{s(y):0\le y\le n\}$. By (d), $s(n)=n+g$, so
$n+g\le M$. Let $t\in\{0,\dots,g-1\}$ and put $l=M-g+t$; then $n\le l<M$. Since $l<M$, there is
$y\le n$ with $l<s(y)$; let $m$ be the least such $y$. Now $s(0)=n\tm\rc{c,a}(0)\le n\le l$, so
$m\ne0$; write $m=x+1$. Then $x<n$, and by the minimality of $m$ every $i\le x$ satisfies
$s(i)\le l$. By (e),
\[
s(x)\le l<s(x+1)\le s(x)+\ind{x\notin A}.
\]
Hence $x\notin A$ and $s(x)=l$. Consequently $x\in\ext A$: we have $x\in\rng n$ and $x\notin A$;
every $y\le x$ satisfies $s(y)\le l=s(x)$; and every $y\le n$ satisfies
$s(y)\le M=l+g-t\le s(x)+(q\tm a)$. Choosing such an $x=x_t$ for every $t<g$, we have
$s(x_t)=M-g+t$, so the points $x_t$ are distinct and $\card{\ext A}\ge g$. Conversely, every
$x\in\ext A$ satisfies $M\le s(x)+g$, and $s(x)<s(x+1)\le M$, since $s(x+1)=s(x)+1$ for
$x\notin A$ by the proof of (e) and $x+1\le n$; and for $x<y$ in $\ext A$ we have $s(x)<s(x+1)\le s(y)$, as $x+1\le y$. So $s$ maps
$\ext A$ injectively into $\{M-g,\dots,M-1\}$, and $\card{\ext A}=g$. Since $\ext A$ is
disjoint from $A$, $\card{\up A}=a+g=q$.
\end{proof}

For example, for $n=7$, $q=4$ and $A=\{1,4\}$ one has $\ext A=\{0,3\}$ and $\up A=\{0,1,3,4\}$.

%% file: sections/selection.tex
This section turns the upper ends of \cref{sec:upper} into $q$-partitions. For $q\le n$, two
admissible sets (\cref{def:admissible}) which lie in each other's upper ends are comparable
(\cref{lem:comparability}); on the lowest rank alone this gives disjoint intervals with tops of a
prescribed size (\cref{cor:packing}). A selection by increasing size then produces a $q$-partition
under a condition on the sizes $d\le a<q$, with one exception at size $d+1$ that
\cref{lem:saturation} absorbs (\cref{prop:criterion}). Two choices of $q$ give parts~(b)
and~(f) of \cref{thm:main} (\cref{prop:targets}), and a third gives exact values for a set of
remainders beyond part~(b) (\cref{cor:remainder}). Throughout, $\up A$ is the upper end of
\cref{def:upper-end} for the $n$ and $q$ of the statement.

\subsection{Comparability}\label{sec:selection-comparability}

\begin{definition}\label{def:admissible}
Let $n,q\in\N$. A finite set $A\subseteq\N$ with $a=\card A$ is \emph{admissible} for $n$ and $q$ if
$A\subseteq\rng n$, $0<a<q$ and $a(q-a)\le n\tm q$.
\end{definition}

\begin{lemma}\label{lem:comparability}
Let $n,q\in\N$ with $q\le n$, and let $A,B$ be admissible for $n$ and $q$ with $a=\card A\le\card B=b$.
\begin{enumerate}[label=(\alph*)]
\item There are no $x,y\in\N$ such that $x\in A\setminus B$, $y\in B\setminus A$, $x\le i$ for
every $i\in A\setminus B$, $y\le i$ for every $i\in B\setminus A$, $a=b$ implies $x<y$,
$A\subseteq\up B$ and $B\subseteq\up A$.
\item If $A\subseteq\up B$ and $B\subseteq\up A$, then $A\subseteq B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose $x$ and $y$ have these properties, and put $c=n-q$. Since $x\in A\subseteq\up B$ and
$x\notin B$, we have $x\in\ext B$, so
\[
\slk B(w)\le\slk B(x)\ (w\le x),\qquad \slk B(w)\le\slk B(x)+(q-b)\ (w\le n),
\]
the conditions at $x$.
Likewise every $z\in B\setminus A$ lies in $\ext A$, so
\[
\slk A(w)\le\slk A(z)\ (w\le z),\qquad \slk A(w)\le\slk A(z)+(q-a)\ (w\le n),
\]
the conditions at $z$.
As $a<q$ and $b<q$, \cref{prop:available}(c) gives $\slk A(w)=n+w-\rc{c,a}(\pre Aw)$ and
$\slk B(w)=n+w-\rc{c,b}(\pre Bw)$ for every $w$. We distinguish whether some point of
$B\setminus A$ exceeds $x$.

Suppose first that some $z\in B\setminus A$ satisfies $x<z$, and let $z$ be the least one. Every
$i\in B$ with $x\le i<z$ lies in $A$: $i\ne x$ because $x\notin B$, and $i\in B\setminus A$ with
$x<i<z$ would contradict the choice of $z$. Put $i_0=\pre Ax$, $j=\pre Bx$, $u=\pre Az$ and
$v=\pre Bz$. By \cref{lem:prefix}(e), $j\le v$ and $i_0+(v-j)<u$. Moreover $a<b$, or $a=b$ and
$i_0=j$: if $a=b$, then $x<y$, and $A$ and $B$ agree below $x$, since a point $i<x$ of $A\setminus B$
would contradict $x\le i$, and a point $i<x$ of $B\setminus A$ would satisfy $i<x<y\le i$; so
$i_0=j$ by \cref{lem:prefix}(d). Since $A$ is admissible, $a(q-a)\le c$ and $q-a>0$, so
\cref{lem:strict}(a) with $g=q-a$ gives, as $(q-a)\tm(b-a)=q-b$,
\[
\rc{c,a}(i_0)+\rc{c,b}(v)+(q-b)<\rc{c,a}(u)+\rc{c,b}(j).
\]
On the other hand the conditions at $z$ with $w=x\le z$ give $\slk A(x)\le\slk A(z)$, that is,
$\rc{c,a}(u)-\rc{c,a}(i_0)\le z-x$, and the conditions at $x$ with $w=z$, where $z\le n$ as $z\in B\subseteq\rng n$, give
$\slk B(z)\le\slk B(x)+(q-b)$, that is, $z-x\le\rc{c,b}(v)-\rc{c,b}(j)+(q-b)$. Together they
contradict the display.

Suppose now that no point of $B\setminus A$ exceeds $x$. Then every $i\in B$ with $x\le i$ lies in
$A$ (again $i\ne x$), and $y\le x$. The sets agree below $y$: a point $i<y$ of $A\setminus B$
would satisfy $i<y\le x\le i$, and a point $i<y$ of $B\setminus A$ would satisfy $y\le i$. By
\cref{lem:prefix}(d), $\pre Ay=\pre By$. By \cref{lem:prefix}(a) and (f),
$\pre Ax\le a$ and $\pre Ax+(b-a)<\pre Bx$. Since $B$ is admissible, $b(q-b)\le c$, and
\cref{lem:strict}(b) with $g=q-b$ gives, as $(b-a)+(q-b)=q-a$,
\[
\rc{c,a}(\pre Ax)+(q-a)<\rc{c,b}(\pre Bx).
\]
By \cref{lem:rounded}(e), $\rc{c,b}(\pre Ay)\le\rc{c,a}(\pre Ay)$. Now the conditions at $z=y$ with
$w=x$, where $x\le n$ as $x\in A\subseteq\rng n$, give $\slk A(x)\le\slk A(y)+(q-a)$, that is,
$x-y\le\rc{c,a}(\pre Ax)-\rc{c,a}(\pre Ay)+(q-a)$, and the conditions at $x$ with $w=y\le x$ give
$\slk B(y)\le\slk B(x)$, that is, $\rc{c,b}(\pre Bx)-\rc{c,b}(\pre By)\le x-y$, where $\pre By=\pre Ay$. Adding,
\[
\rc{c,b}(\pre Bx)\le\rc{c,a}(\pre Ax)+(q-a)+\bigl(\rc{c,b}(\pre Ay)-\rc{c,a}(\pre Ay)\bigr)
\le\rc{c,a}(\pre Ax)+(q-a),
\]
which contradicts the previous display.

(b) Suppose $A\not\subseteq B$. Then also $B\not\subseteq A$, for otherwise $B\subseteq A$ and
$a\le b$ give $A=B$. Let $x$ be the least element of $A\setminus B$ and $y$ the least element of
$B\setminus A$. If $a<b$, then $x,y$ have all properties excluded by (a). If $a=b$, then $x\ne y$,
since $x\in A$ and $y\notin A$; if $x<y$, (a) applies as stated, and if $y<x$, (a) applies with
the roles of $A$ and $B$ exchanged, which is allowed because $b\le a$. In every case (a) gives a
contradiction.
\end{proof}

On the lowest rank alone, the upper ends give, for $1\le d\le n$ and every $q$ with
$d\le q\le T(n,d)$, pairwise disjoint intervals with all $d$-sets as bottoms and all tops of size exactly $q$.

\begin{corollary}\label{cor:packing}
Let $n,d,q\in\N$ with $1\le d\le n$ and $d\le q\le T(n,d)$. Then there is a map $A\mapsto W(A)$ from
the finite subsets of $\N$ to the finite subsets of $\N$ such that
\begin{enumerate}[label=(\alph*)]
\item every $A\subseteq\rng n$ with $\card A=d$ satisfies $A\subseteq W(A)$, $W(A)\subseteq\rng n$
and $\card{W(A)}=q$;
\item for all $A,B\subseteq\rng n$ with $\card A=\card B=d$ and every finite $X\subseteq\N$ with
$A\subseteq X\subseteq W(A)$ and $B\subseteq X\subseteq W(B)$, one has $A=B$.
\end{enumerate}
\end{corollary}

\begin{proof}
Write $q=d+e$. If $e=0$, take $W(A)=A$; then $X=A$ and $X=B$ in (b). Let $e\ge1$. From
$e\le r(n,d)$ we get $(d+1)e\le n-d$, hence $q\le n$ and $de\le n-q$, so every $A\subseteq\rng n$
with $\card A=d$ is admissible for $n$ and $q$. For such $A$, \cref{prop:available}(a), (b) and (f)
give $A\subseteq\up A\subseteq\rng n$ and $q\le\card{\up A}$, so we can choose a set $W(A)$ with
$A\subseteq W(A)\subseteq\up A$ and $\card{W(A)}=q$; for all other $A$ put $W(A)=A$. This gives
(a). For (b), $A\subseteq X\subseteq W(B)\subseteq\up B$ and $B\subseteq X\subseteq
W(A)\subseteq\up A$, so \cref{lem:comparability}(b) gives $A\subseteq B$, and $A=B$ because
$\card A=\card B$.
\end{proof}

\begin{lemma}\label{lem:saturation}
Let $n,d,q\in\N$ with $0<d$, $d<q$, $q\le n$ and $n\tm d=(q\tm d)(d+1)$. For every
$X\in\lay{d+1}$ there is $A\in\lay d$ with $A\subseteq X$ and $X\subseteq\up A$.
\end{lemma}

\begin{proof}
Every $A\in\lay d$ is admissible for $n$ and $q$, since $0<d<q$ and $n-d=(q-d)(d+1)$ gives
$n-q=d(q-d)$. Put $Z_A=\shad{\up A}A$ for $A\in\lay d$ and run the count of the proof of
\cref{prop:ceiling} with $\up A$ in place of $U_A$. By \cref{prop:available}(a), (b) and (f),
$A\subseteq\up A\subseteq\rng n$ and $\card{Z_A}=\card{\up A}-d\ge q-d$, so $Z_A\subseteq\lay{d+1}$.
The sets $Z_A$ are pairwise disjoint: $Y\in Z_A\cap Z_B$ gives $A\subseteq Y\subseteq\up B$,
$B\subseteq Y\subseteq\up A$ and $\card A=\card B$, so $A=B$ by \cref{lem:comparability}(b). As
$\binom n{d+1}(d+1)=\binom nd(n-d)=\binom nd(q-d)(d+1)$, the inequalities of that count for these sets are
equalities, so the sets $Z_A$ cover $\lay{d+1}$, and $X\in Z_A$ gives $A\subseteq X\subseteq\up A$.
\end{proof}

For $n=cd+c-1$ Keller, Shen, Streib and Young prove that every $(d+1)$-subset of $[n]$ lies in
exactly one of their intervals $[A,f_c(A)]$ with $\card A=d$ \cite[Lemma~3.3, Section~3]{KSSY2011}.

\subsection{Selection}\label{sec:selection-criterion}

\begin{definition}\label{def:selection}
Let $n,d,q\in\N$. For a finite set $A\subseteq\N$ put $\upq A=\up A$ if $\card A<q$ and $\upq A=A$
otherwise. By recursion on $\card A$, a finite set $A\subseteq\N$ is \emph{selected} for $n$, $d$
and $q$ if $d\le\card A$ and there is no selected set $B$ with $\card B<\card A$, $B\subseteq A$ and
$A\subseteq\upq B$. The triple $(n,d,q)$ satisfies the \emph{selection criterion} if $0<d$, $q\le n$,
and every $a\in\N$ with $d\le a<q$ satisfies
\[
a(q-a)\le n-q\qquad\text{or}\qquad\bigl(a=d+1\ \text{and}\ n\tm d=(q\tm d)(d+1)\bigr).
\]
\end{definition}

\begin{proposition}\label{prop:criterion}
Let $n,d,q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Every finite $A\subseteq\N$ satisfies $A\subseteq\upq A$.
\item Every finite $A\subseteq\N$ with $\card A=d$ is selected for $n$, $d$ and $q$.
\end{enumerate}
Suppose now that $(n,d,q)$ satisfies the selection criterion.
\begin{enumerate}[label=(\alph*),resume]
\item If $A\subseteq\rng n$ is selected and $\card A<q$, then $A$ is admissible for $n$ and $q$.
\item If $A,B\subseteq\rng n$ are selected, $\card A\le\card B$, $A\subseteq\upq B$ and
$B\subseteq\upq A$, then $A=B$.
\item $\Hp(n,d,q)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $\card A<q$, this is \cref{prop:available}(a); otherwise $\upq A=A$.

(b) $d\le\card A$, and no selected $B$ has $\card B<d$, since a selected set has at least $d$
elements.

(c) Let $a=\card A$. As $A$ is selected, $d\le a<q$, and $a>0$ because $d>0$. If $a(q-a)\le n-q$,
$A$ is admissible. Otherwise the criterion gives $a=d+1$ and $n\tm d=(q\tm d)(d+1)$. Then $d<q$,
and \cref{lem:saturation} applied to $X=A\in\lay{d+1}$ gives $B\in\lay d$ with $B\subseteq A$ and
$A\subseteq\up B$. Here $\card B=d<q$, so $\upq B=\up B$, and $B$ is selected by (b). Since
$\card B<\card A$, this contradicts the selection of $A$.

(d) First, $A\subseteq B$. If $\card B<q$, then $\card A<q$ as well, so $\upq A=\up A$ and
$\upq B=\up B$; by (c) both sets are admissible, and \cref{lem:comparability}(b) gives
$A\subseteq B$. If $\card B\ge q$, then $\upq B=B$ and $A\subseteq B$ is a hypothesis. Now if
$\card A<\card B$, then $A$ is a selected set with $\card A<\card B$, $A\subseteq B$ and
$B\subseteq\upq A$, which contradicts the selection of $B$. Hence $\card A=\card B$, and
$A\subseteq B$ gives $A=B$.

(e) Let $P$ be the set of the pairs $(A,\upq A)$ with $A\subseteq\rng n$ selected; it is finite.
We show $\Prt(n,d,q,P)$.

Condition (i) of \cref{def:partition}. Let $A\subseteq\rng n$ be selected. Then $d\le\card A$, and
$A\subseteq\upq A$ by (a). If $\card A<q$, then $\upq A=\up A\subseteq\rng n$ by
\cref{prop:available}(b), and since $0<d\le\card A$ and $q\le n$,
\cref{prop:available}(f) gives $q\le\card{\up A}$. If $\card A\ge q$, then $\upq A=A\subseteq\rng n$
and $q\le\card A$.

Condition (ii). Let $X\subseteq\rng n$ with $d\le\card X$. If $X$ is selected, the pair
$(X,\upq X)$ contains $X$ by (a). Otherwise, as $d\le\card X$, by the definition of selection there
is a selected $A$ with $\card A<\card X$, $A\subseteq X$ and $X\subseteq\upq A$; then
$A\subseteq\rng n$ and $(A,\upq A)\in P$ contains $X$. For uniqueness, let $(A,\upq A)$ and
$(B,\upq B)$ be pairs of $P$ with $A\subseteq X\subseteq\upq A$ and $B\subseteq X\subseteq\upq B$.
Then $A\subseteq\upq B$ and $B\subseteq\upq A$; exchanging the names if necessary we may assume
$\card A\le\card B$, and (d) gives $A=B$, hence equal pairs.
\end{proof}

Ge, Lin and Shen build intervals $[A,f_\delta(A)]$ from a circular representation of $[n]$ at a
density $\delta$, prove their disjointness within and across ranks under numerical conditions on
the densities \cite[Propositions~3.3--3.5]{GLS2012}, and, in the proof of
\cite[Theorem~4.1]{GLS2012}, add the intervals rank by rank, keeping those whose bottom is not yet
covered.

\begin{proposition}\label{prop:targets}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $n,d,q\in\N$ with $0<d$ and $(q+2)^2\le4(n+1)$. Then $\Hp(n,d,q)$.
\item Let $n,d\in\N$ with $0<d$, $d\le n$ and $r(n,d)\le d+2$. Then $(n,d,T(n,d))$ satisfies the
selection criterion.
\item Let $n,d\in\N$ with $0<d$, $d\le n$ and $r(n,d)\le d+2$. Then $\Hp(n,d,T(n,d))$.
\item Let $n,d\in\N$ with $0<d$, $d\le n$ and $n\le d^2+5d+2$. Then $\Hp(n,d,T(n,d))$.
\item Let $n,d\in\N$ with $0<d$. Then $\Hp\bigl(n,d,\isqrt(4(n+1))\tm2\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We verify the selection criterion for $(n,d,q)$ and apply \cref{prop:criterion}(e). First,
$0<d$. Expanding, $(q+2)^2\le4(n+1)$ is $q^2+4q\le4n$, so $q\le n$. Let $d\le a<q$. Since
$(q-2a)^2\ge0$,
\[
4a(q-a)=q^2-(q-2a)^2\le q^2\le4n-4q=4(n-q),
\]
so $a(q-a)\le n-q$, the first alternative of the criterion.

(b) Put $k=r(n,d)=\fl{(n-d)/(d+1)}$, so that $T(n,d)=d+k$ and $k(d+1)\le n-d$. Then
$k\le k(d+1)\le n-d$, so $q=d+k\le n$, and $n-q=n-d-k\ge k(d+1)-k=dk$. Let $d\le a<d+k$.
\begin{itemize}
\item If $a=d$, then $a(q-a)=dk\le n-q$.
\item If $a=d+1$ and $n-d=k(d+1)$, then $q\tm d=k$, and the second alternative of the criterion
holds. If $a=d+1$ and $n-d\ne k(d+1)$, then $n-d\ge k(d+1)+1$, so $n-q\ge dk+1$, while
$a(q-a)=(d+1)(k-1)=dk+k-d-1\le dk+1$, because $k\le d+2$.
\item If $a=d+j$ with $j\ge2$, then $j<k\le d+2$ and
\[
a(q-a)=(d+j)(k-j)=dk+j(k-d-j)\le dk+j(2-j)\le dk\le n-q.
\]
\end{itemize}

(c) By (b) and \cref{prop:criterion}(e).

(d) By (c) it suffices that $r(n,d)\le d+2$, that is, $\fl{(n-d)/(d+1)}<d+3$, that is,
$n-d<(d+3)(d+1)$. This holds because $n\le d^2+5d+2<d+(d+3)(d+1)=d^2+5d+3$.

(e) Put $z=\isqrt(4(n+1))$. Since $2^2\le4(n+1)$, $z\ge2$, so $(z\tm2)+2=z$ and
$\bigl((z\tm2)+2\bigr)^2=z^2\le4(n+1)$. Part (a) with $q=z\tm2$ gives the assertion.
\end{proof}

Part~(d) is part~(b) of \cref{thm:main} and part~(e) is part~(f). The argument of part~(a) also
gives the following target.

\begin{corollary}\label{cor:sqrt}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $n,d\in\N$ with $1\le d$. Then $\Hp\bigl(n,d,\isqrt(4n+7)\tm2\bigr)$.
\item Let $n\in\N$ with $1\le n$. Then $\isqrt(4n+7)\tm2$ is the least element of
$\{T(n,d):1\le d\le n\}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Put $z=\isqrt(4n+7)$; then $z\ge2$, and $q=z-2$ satisfies $(q+2)^2\le4n+7$, that is,
$q^2+4q\le4n+3$. Hence $q\le n$, and for $d\le a<q$, as in the proof of \cref{prop:targets}(a),
$4a(q-a)\le q^2\le4(n-q)+3$, so $a(q-a)\le n-q$. The criterion holds with its first alternative,
and \cref{prop:criterion}(e) gives the assertion.

(b) For $1\le d\le n$, (a) and \cref{prop:ceiling}(a) give $z-2\le T(n,d)$. As $4n+7\ge11$, $z\ge3$,
and $4n+7<(z+1)^2$. If $z=2j$, then $n\le j^2+j-2$; for $d=j-1$ we have $1\le d\le n$ and
$n-d\le j^2-1<j(d+1)$, so $T(n,d)\le(j-1)+(j-1)=z-2$. If $z=2j+1$, then $n\le j^2+2j-1$; for
$d=j$ we have $1\le d\le n$ and $n-d\le j^2+j-1<j(d+1)$, so $T(n,d)\le j+(j-1)=z-2$.
\end{proof}

Beyond the range of part~(b) of \cref{thm:main}, the selection criterion still gives exact values
for a set of remainders. Write $n=d+(d+1)r+s$ with $s\le d$.

\begin{corollary}\label{cor:remainder}
Let $d,r,s\in\N$ with $1\le d$ and $s\le d$, and put $n=d+(d+1)r+s$.
\begin{enumerate}[label=(\alph*)]
\item $(n,d,d+r)$ satisfies the selection criterion if and only if $r\le d+2$ or
$\fl{(r\tm d)^2/4}\le s$.
\item If $(n,d,d+r)$ satisfies the selection criterion, then $r\le d+\isqrt(4d+3)$.
\item If $\fl{(r\tm d)^2/4}\le s$, then $\Hp(n,d,d+r)$, $r(n,d)=r$ and $\Dopt(n,d)=d+r$.
\item If $2\le s$, then $\Dopt\bigl(d+(d+1)(d+3)+s,\,d\bigr)=d+(d+3)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Put $q=d+r$. Since $n\tm d=(d+1)r+s$ with $s<d+1$, $r(n,d)=r$, and $d\le q\le n$.

(a) If $r\le d+2$, the criterion holds by \cref{prop:targets}(b). Let $\fl{(r\tm d)^2/4}\le s$. We
verify the criterion with its first alternative throughout: $0<d$, $q\le n$, and for
$a=d+j$ with $0\le j<r$ we show $a(q-a)\le n-q$. Put $u=r-j\ge1$; then $q-a=u$ and
$n-q=d(j+u)+s$, so the inequality is $(d+j)u\le d(j+u)+s$, that is, $ju\le dj+s$. If $u\le d$, then
$ju\le jd$. Otherwise write $u=d+w$; the inequality becomes $jw\le s$, and since $j+w=r-d$,
\[
4jw\le(j+w)^2=(r\tm d)^2,\qquad\text{so}\qquad jw\le\fl{(r\tm d)^2/4}\le s .
\]
Conversely, let $r>d+2$ and $\fl{(r\tm d)^2/4}>s$, write $r=d+t$ with $t\ge3$, and put
$a=d+\lceil t/2\rceil$. Then $d+1<a<q$, $q-a=d+\fl{t/2}$, $n-q=d(d+t)+s$ and
\[
a(q-a)=d(d+t)+\lceil t/2\rceil\fl{t/2}=d(d+t)+\fl{t^2/4}>n-q,
\]
so neither alternative of the criterion holds at $a$.

(b) If $r\le d+2$, then $r\le d+\isqrt(4d+3)$, since $\isqrt(4d+3)\ge2$. Otherwise (a) gives
$\fl{(r\tm d)^2/4}\le s\le d$, so $(r\tm d)^2\le4d+3$ and $r\tm d\le\isqrt(4d+3)$.

(c) By (a) and \cref{prop:criterion}(e), $\Hp(n,d,q)$. Then $d+r\le\Dopt(n,d)$ by
\cref{def:optimum}(a), and $\Dopt(n,d)\le T(n,d)=d+r$ by \cref{def:optimum}(c).

(d) This is (c) with $r=d+3$, since $\fl{3^2/4}=2\le s$.
\end{proof}

In \cref{cor:remainder}(d) the length is $d^2+5d+3+s$, outside the range of part~(b) of
\cref{thm:main}.

%% file: sections/words.tex
This section and the next two prove part (c) of \cref{thm:main}. Here an interval is produced
from a set $X\subseteq\rng n$ by reading the word of its memberships from the position $n-1$ down
to the position $0$ with an automaton; every run of the automaton outputs one interval. The
section defines the runs and counts them (\cref{lem:runs}), shows that a local condition on the
steps of the automaton makes every output an interval with a large bottom and a large top that contains $X$ and depends only
on the positions it fixes (\cref{lem:sound}), and concludes that $\Hp(n,d,T)$ holds as soon as every
set of size at least $d$ has exactly one run from the state $1$ (\cref{prop:conversion}). \Cref{sec:counting} reduces
that last condition to a finite test, and \cref{sec:certificates} carries out the test for
$d\le3$.

\subsection{Automata and their runs}\label{sec:words-runs}

Lists are finite sequences that may repeat entries. We write $[x_1,\dots,x_k]$ for a list,
$[\,]$ for the empty list, $\lambda\mathbin{\frown}\mu$ for the concatenation of two lists and
$\card\lambda$ for the length of a list $\lambda$; a list $\mu$ is a \emph{permutation} of $\lambda$
if it has the same entries with the same multiplicities. A bit is an element of $\{0,1\}$, and for
a condition $E$ the bit $\ind E$ is as in \cref{sec:conventions}.

\begin{definition}\label{def:automaton}
The \emph{labels} are $0$, $1$ and $\free$ (forbidden, mandatory and free); a bit $b$ is read as
the label $b$, its \emph{literal label}. An \emph{automaton} $M$ consists of a transition function
$\delta\colon\N\times\{0,1,\free\}\to\N$, a predicate on $\N$ whose elements are the
\emph{accepting} states, and two functions $l,w\colon\N\to\N$, the \emph{potentials}. The states of
$M$ are the natural numbers; the state $0$ plays the role of a missing destination.
\begin{enumerate}[label=(\roman*)]
\item For $i\in\N$, a label $s$ and a pair $(B,U)$ of finite subsets of $\N$ put
$\mathrm{push}_i(0,(B,U))=(B,U)$, $\mathrm{push}_i(1,(B,U))=(B\cup\{i\},U\cup\{i\})$ and
$\mathrm{push}_i(\free,(B,U))=(B,U\cup\{i\})$.
\item For a state $j$ and a bit $b$ let $\mathrm{exits}(j,b)$ be the list obtained from
$[\delta(j,b),\delta(j,\free)]$ by deleting the entries equal to $0$. For a list $Q$ of states,
$\adv b Q$ is the concatenation of the lists $\mathrm{exits}(j,b)$ over the entries $j$ of $Q$, in
the order of $Q$.
\item For a state $j$, $n\in\N$ and a finite set $X\subseteq\N$ the list $\runs j(n,X)$ of pairs
of finite subsets of $\N$ is defined by recursion on $n$. The list $\runs j(0,X)$ is
$[(\varnothing,\varnothing)]$ if $j\ne0$ and $j$ is accepting, and $[\,]$ otherwise. For
$n\in\N$ and a label $s$ let $\sigma_s$ be $[\,]$ if $\delta(j,s)=0$, and otherwise the list
obtained from $\runs{\delta(j,s)}(n,X)$ by applying $\mathrm{push}_n(s,\cdot)$ to every entry; then
\[
\runs j(n+1,X)=\sigma_{\ind{n\in X}}\mathbin{\frown}\sigma_\free .
\]
\item For a list $Q$ of states, $\cnt(n,X,Q)=\sum_{j}\card{\runs j(n,X)}$, the sum over the
entries $j$ of $Q$ with their multiplicities, and $\wt(Q)$ is the number of entries $j$ of $Q$,
with their multiplicities, such that $j\ne0$ and $j$ is accepting.
\end{enumerate}
\end{definition}

The following terms describe the recursion of (iii). A \emph{ternary word} of length $n$ is
a word $t_{n-1}\cdots t_0$ over the labels $0$, $1$, $\free$, read from the position $n-1$ down to
$0$; it is \emph{accepted} from a state $j$ if the path $j_n=j$,
$j_{i}=\delta(j_{i+1},t_i)$ for $i=n-1,\dots,0$, has $j_i\ne0$ for every $i<n$ and ends in a
nonzero accepting state $j_0$. The \emph{binary word} of $X\subseteq\rng n$ is its membership word
$\ind{n-1\in X}\cdots\ind{0\in X}$, and a binary word is \emph{compatible} with a ternary word if
they agree at every position where the ternary word is not $\free$. The family of intervals of
\cref{prop:conversion} is the set of the entries of the lists $\runs1(n,X)$ for $X\subseteq\rng n$,
while the counts $\cnt$ keep the repetitions.

The potentials control the outputs through additive path weights. For $d\in\N$ give an edge
labelled $0$ the weight $-1$ and an edge labelled $1$ or $\free$ the weight $d$; the weight of a path is the sum of
the weights of its edges, so a path of length $n$ with $\card U$ edges not labelled $0$ has weight
$(d+1)\card U-n$. The step condition of \cref{def:correct}(i) below says that $l$ falls by at most
one along an edge labelled $1$ and does not fall along other edges, and that $w$ falls along an
edge by at most the weight of the edge. Summed along an accepted path that ends in a safe
accepting state, these give conditions~(4) and~(5) of soundness, and \cref{lem:sound} carries out
this summation one step at a time.

\begin{lemma}\label{lem:runs}
Let $M$ be an automaton, $X\subseteq\N$ finite, $n\in\N$ and $Q$ a list of states.
\begin{enumerate}[label=(\alph*)]
\item $\cnt(0,X,Q)=\wt(Q)$.
\item $\cnt(n+1,X,Q)=\cnt(n,X,\adv{\ind{n\in X}}Q)$.
\item If $Q'$ is a permutation of $Q$, then $\cnt(n,X,Q)=\cnt(n,X,Q')$.
\end{enumerate}
\end{lemma}

\begin{proof}
All three parts are proved by induction on $Q$, and the counts of concatenated lists add. (a) A
single state $j$ contributes $\card{\runs j(0,X)}$, which is $1$ if $j\ne0$ and $j$ is accepting
and $0$ otherwise. (c) A permutation of $Q$ permutes the summands. (b) It suffices to show, for a
state $j$ and $b=\ind{n\in X}$, that $\card{\runs j(n+1,X)}$ is the sum of $\card{\runs k(n,X)}$
over the entries $k$ of $\mathrm{exits}(j,b)$. The left side is $\card{\sigma_b}+\card{\sigma_\free}$,
and $\mathrm{push}_n$ preserves the length of a list, so $\card{\sigma_s}$ is $0$ if
$\delta(j,s)=0$ and $\card{\runs{\delta(j,s)}(n,X)}$ otherwise; this is the right side, since
$\mathrm{exits}(j,b)$ consists of those of $\delta(j,b),\delta(j,\free)$ that are nonzero, in this
order.
\end{proof}

\subsection{Correct automata and sound outputs}\label{sec:words-sound}

\begin{definition}\label{def:correct}
Let $M$ be an automaton with transition function $\delta$ and potentials $l,w$, and let
$d,\Lambda,o\in\N$.
\begin{enumerate}[label=(\roman*)]
\item The \emph{step} from a state $j$ with a label $s$ \emph{passes} for $d$ and $\Lambda$ if
$\delta(j,s)=0$, or $k=\delta(j,s)$ satisfies $k<\Lambda$,
\[
l(j)\le l(k)+\ind{s=1}\quad\text{and}\quad w(j)+1\le w(k)+(d+1)\ind{s\ne0}.
\]
\item A state $j$ is \emph{safe} for $d$, $\Lambda$ and $o$ if $l(j)=0$ and $w(j)\le o$ whenever $j$ is
accepting, and the steps from $j$ with the three labels $0$, $1$ and $\free$ pass for $d$ and
$\Lambda$.
\item $M$ is \emph{correct} for $d$, $\Lambda$ and $o$ if $1<\Lambda$, $d\le l(1)$,
$d(d\tm1)+o\le w(1)$ and every state $j<\Lambda$ is safe for $d$, $\Lambda$ and $o$.
\item For a state $j$, $n\in\N$, a finite set $X\subseteq\N$ and a pair $(B,U)$ of finite subsets
of $\N$, the pair is \emph{sound} for $M$, $d$, $o$, $j$, $n$ and $X$ if
\begin{enumerate}[label=(\arabic*)]
\item $B\subseteq X$, and every $i\in X$ with $i<n$ lies in $U$;
\item $U\subseteq\rng n$;
\item $B\subseteq U$;
\item $l(j)\le\card B$;
\item $w(j)+n\le(d+1)\card U+o$;
\item for every finite set $Y\subseteq\N$ such that $B\subseteq Y$ and every $i\in Y$ with $i<n$
lies in $U$, the pair $(B,U)$ is an entry of $\runs j(n,Y)$.
\end{enumerate}
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:sound}
Let $M$ be an automaton with transition function $\delta$, and let $d,\Lambda,o,n\in\N$, a state $j$, a
finite set $X\subseteq\N$ and a pair $p$ of finite subsets of $\N$ be given.
\begin{enumerate}[label=(\alph*)]
\item Let $s$ be a label with $\delta(j,s)\ne0$ such that $s=\ind{n\in X}$ or $s=\free$, let the
step from $j$ with $s$ pass for $d$ and $\Lambda$, and let $p$ be sound for $M$, $d$, $o$,
$\delta(j,s)$, $n$ and $X$. Then $\mathrm{push}_n(s,p)$ is sound for $M$, $d$, $o$, $j$, $n+1$ and
$X$.
\item If $M$ is correct for $d$, $\Lambda$ and $o$, $j<\Lambda$ and $p$ is an entry of $\runs j(n,X)$, then
$p$ is sound for $M$, $d$, $o$, $j$, $n$ and $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $p=(B,U)$, $k=\delta(j,s)$ and $\mathrm{push}_n(s,p)=(B',U')$. Since $k\ne0$, the
passing step gives $l(j)\le l(k)+\ind{s=1}$ and $w(j)+1\le w(k)+(d+1)\ind{s\ne0}$. By~(2) for $p$,
$n\notin U$, and by~(3) $n\notin B$. If $s=1$ then $n\in X$, and if $s=0$ then $n\notin X$, because
the label $s$ is the literal label of $\ind{n\in X}$ in these cases. We verify the six conditions
for $(B',U')$ and the length $n+1$.

(1) $B'$ is $B$, or $B\cup\{n\}$ when $s=1$, and then $n\in X$; so $B'\subseteq X$. Let $i\in X$
with $i<n+1$. If $i<n$, then $i\in U\subseteq U'$. If $i=n$, then $s\ne0$ since $n\in X$, and
$n\in U'$ by the definition of $\mathrm{push}_n$.

(2) $U\subseteq\rng n\subseteq\rng{n+1}$, and $n\in\rng{n+1}$.

(3) For $s=0$ and $s=\free$, $B'=B\subseteq U\subseteq U'$; for $s=1$, $B\cup\{n\}\subseteq
U\cup\{n\}$.

(4) Since $n\notin B$, $\card{B'}=\card B+\ind{s=1}\ge l(k)+\ind{s=1}\ge l(j)$.

(5) Since $n\notin U$, $\card{U'}=\card U+\ind{s\ne0}$, so
\[
w(j)+n+1\le w(k)+n+(d+1)\ind{s\ne0}\le(d+1)\card U+o+(d+1)\ind{s\ne0}=(d+1)\card{U'}+o .
\]

(6) Let $Y$ be finite with $B'\subseteq Y$ such that every $i\in Y$ with $i<n+1$ lies in $U'$.
Then $B\subseteq B'\subseteq Y$, and every $i\in Y$ with $i<n$ lies in $U'$ and differs from $n$,
hence lies in $U$. By~(6) for $p$, $p$ is an entry of $\runs k(n,Y)$, so $\mathrm{push}_n(s,p)$ is
an entry of the list $\sigma_s$ formed from $\runs k(n,Y)$ in the definition of $\runs j(n+1,Y)$.
If $s=\free$ this list is the second part of $\runs j(n+1,Y)$. If $s=1$, then $n\in B'\subseteq Y$;
if $s=0$, then $n\notin Y$, since $n\in Y$ would give $n\in U'=U$, contrary to $n\notin U$. In both cases $s$ is the literal
label $\ind{n\in Y}$, and $\sigma_s$ is the first part of $\runs j(n+1,Y)$.

(b) By induction on $n$, for all states $j<\Lambda$ and all pairs $p$ at once. For $n=0$, an entry of
$\runs j(0,X)$ exists only if $j\ne0$ and $j$ is accepting, and then $p=(\varnothing,\varnothing)$.
Safety of $j$ gives $l(j)=0$ and $w(j)\le o$, which are~(4) and~(5); (1) to~(3) hold trivially,
and~(6) holds because $\runs j(0,Y)=[(\varnothing,\varnothing)]$ for every $Y$. For the length
$n+1$, an entry of $\runs j(n+1,X)$ lies in $\sigma_s$ for $s=\ind{n\in X}$ or $s=\free$, so
$\delta(j,s)\ne0$ and $p=\mathrm{push}_n(s,p')$ for an entry $p'$ of $\runs{\delta(j,s)}(n,X)$. The
step from $j$ with $s$ passes, since $j<\Lambda$ is safe, and since $\delta(j,s)\ne0$ it gives
$\delta(j,s)<\Lambda$. By the induction hypothesis $p'$ is sound for $\delta(j,s)$, $n$ and $X$, and
part~(a) gives the assertion.
\end{proof}

\subsection{From unique runs to a partition}\label{sec:words-conversion}

\begin{proposition}\label{prop:conversion}
Let $M$ be an automaton and $d,\Lambda,o,n\in\N$. Suppose that $M$ is correct for $d$, $\Lambda$ and $o$,
that for every $X\subseteq\rng n$ with $d\le\card X$ there is a pair $p$ with
$\runs1(n,X)=[p]$, that $0<d$ and that $d\le n$. Then $\Hp(n,d,T(n,d))$.
\end{proposition}

\begin{proof}
Let $P$ be the set of all pairs that are entries of $\runs1(n,X)$ for some $X\subseteq\rng n$.
Since $1<\Lambda$, \cref{lem:sound}(b) applies to the state $1$: every entry $(B,U)$ of $\runs1(n,X)$ is
sound for $M$, $d$, $o$, $1$, $n$ and $X$. We show $\Prt(n,d,T(n,d),P)$ (\cref{def:partition}).

Let $(B,U)\in P$. By~(4) of soundness and correctness, $d\le l(1)\le\card B$; by~(3) and~(2),
$B\subseteq U\subseteq\rng n$. By~(5) and correctness, where $d(d\tm1)=d(d-1)$ since $1\le d$,
$d(d-1)+o+n\le w(1)+n\le(d+1)\card U+o$, that is,
\[
(d+1)\card U\ge n+d(d-1).
\]
Since $d\le n$, $T(n,d)=\fl{(n+d(d-1)+d)/(d+1)}$, as $n+d(d-1)+d=(d+1)d+(n-d)$.
The display gives $n+d(d-1)+d\le(d+1)\card U+d$, hence
$T(n,d)\le\fl{((d+1)\card U+d)/(d+1)}=\card U$.

Let $X\subseteq\rng n$ with $d\le\card X$, and let $\runs1(n,X)=[p]$ with $p=(B,U)$. Then $p\in P$,
and~(1) gives $B\subseteq X$ and $X\subseteq U$, since every element of $X$ is smaller than $n$.
Let $(B',U')\in P$ with $B'\subseteq X\subseteq U'$; it is an entry of $\runs1(n,Y)$ for some
$Y\subseteq\rng n$, and so it is sound for $M$, $d$, $o$, $1$, $n$ and $Y$. Condition~(6) applied
to $X$, which satisfies $B'\subseteq X$ and $X\subseteq U'$, shows that $(B',U')$ is an entry of
$\runs1(n,X)=[p]$, so $(B',U')=p$.
\end{proof}

%% file: sections/counting.tex
To apply \cref{prop:conversion} simultaneously at every length, we must certify its unique-run
hypothesis for every eligible input, that is, for every $n$ and every $X\subseteq\rng n$ with
$d\le\card X$. This section reduces it to finitely many conditions on a second machine, whose rows
describe the lists of states that the automaton can occupy after reading a part of the binary word
of $X$, together with the number of elements of $X$ read so far, truncated at $d$. Without a time
coordinate such a machine is an ordinary certificate and gives the hypothesis at every length; with
a time modulo $d+1$ it is a periodic certificate and gives it at the lengths $n$ with
$n\bmod(d+1)=d$ (\cref{prop:counting}). Both are applied in \cref{sec:certificates}, the first in
degrees one and two and the second in degree three. The prefix counts $\pre Xn$ are those of
\cref{def:prefix}.

\begin{definition}\label{def:ordinary}
A \emph{counting machine} $\mathcal D$ consists of three functions: $i\mapsto Q_i$, which assigns a list of
states to every \emph{row} $i\in\N$; $i\mapsto u_i\in\N$, the \emph{count} of the row; and
$(i,b)\mapsto i_b\in\N$, defined for rows $i$ and bits $b$, the \emph{destinations}. A \emph{time
coordinate} for $\mathcal D$ is a function $\tau\colon\N\to\N$, and $\tau_i=\tau(i)$ is the \emph{time} of
the row $i$. Let $M$ be an automaton and $d,K\in\N$.
\begin{enumerate}[label=(\roman*)]
\item For a row $i$ and a bit $b$, the \emph{transition} of $\mathcal D$ from $i$ with $b$ is \emph{valid}
for $M$, $d$ and $K$ if $i_b<K$, $u_{i_b}=\min(d,u_i+b)$, and $\adv bQ_i$ is a permutation of
$Q_{i_b}$.
\item A row $i$ is \emph{consistent} for $M$, $d$ and $K$ if $\wt(Q_i)=\ind{d\le u_i}$ and the
transitions from $i$ with $b=0$ and with $b=1$ are valid for $M$, $d$ and $K$.
\item $\mathcal D$ is an \emph{ordinary certificate} for $M$, $d$ and $K$ if $0<K$, $Q_0=[1]$, $u_0=0$
and every row $i<K$ is consistent for $M$, $d$ and $K$.
\item For a time coordinate $\tau$, a row $i$ is \emph{periodically consistent} for $M$, $\tau$,
$d$ and $K$ if $\wt(Q_i)=1$ whenever $d\le u_i$ and $\tau_i\bmod(d+1)=d$, the transitions from $i$
with $b=0$ and with $b=1$ are valid for $M$, $d$ and $K$, and
$\tau_{i_0}=\tau_{i_1}=(\tau_i+1)\bmod(d+1)$.
\item For a time coordinate $\tau$, $\mathcal D$ is a \emph{periodic certificate} for $M$, $\tau$, $d$ and
$K$ if $0<K$, $Q_0=[1]$, $u_0=0$, $\tau_0=0$ and every row $i<K$ is periodically consistent for
$M$, $\tau$, $d$ and $K$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:counting}
Let $M$ be an automaton, $\mathcal D$ a counting machine and $d,K,\Lambda,o,n\in\N$, and suppose that $M$ is
correct for $d$, $\Lambda$ and $o$, that $0<d$ and that $d\le n$.
\begin{enumerate}[label=(\alph*)]
\item If $\mathcal D$ is an ordinary certificate for $M$, $d$ and $K$, then $\Hp(n,d,T(n,d))$.
\item If $\tau$ is a time coordinate for $\mathcal D$, $\mathcal D$ is a periodic certificate for $M$, $\tau$, $d$
and $K$, and $n\bmod(d+1)=d$, then $\Hp(n,d,T(n,d))$.
\end{enumerate}
\end{proposition}

\begin{proof}
In both parts we show that $\card{\runs1(n,X)}=1$ for every $X\subseteq\rng n$ with
$d\le\card X$; a list of length one is $[p]$ for its entry $p$, so \cref{prop:conversion} then gives
$\Hp(n,d,T(n,d))$. For such $X$ every element is smaller than $n$, so $\pre Xn=\card X$, and
$\cnt(n,X,[1])=\card{\runs1(n,X)}$.

(a) We first show that for every finite set $X\subseteq\N$, every row $i<K$ and every $m\in\N$,
\[
\cnt(m,X,Q_i)=\ind{d\le u_i+\pre Xm},
\]
by induction on $m$, for all rows $i<K$ at once. For $m=0$, \cref{lem:runs}(a) and the
consistency of $i$ give $\cnt(0,X,Q_i)=\wt(Q_i)=\ind{d\le u_i}$, and $\pre X0=0$. For the length
$m+1$ put $b=\ind{m\in X}$. The transition from $i$ with $b$ is valid, so $i_b<K$,
$u_{i_b}=\min(d,u_i+b)$ and $\adv bQ_i$ is a permutation of $Q_{i_b}$. By \cref{lem:runs}(b),
\cref{lem:runs}(c) and the induction hypothesis at the row $i_b$,
\[
\cnt(m+1,X,Q_i)=\cnt(m,X,\adv bQ_i)=\cnt(m,X,Q_{i_b})=\ind{d\le\min(d,u_i+b)+\pre Xm}.
\]
By \cref{lem:prefix}(b), $\pre X{m+1}=\pre Xm+b$. The conditions $d\le\min(d,u_i+b)+\pre Xm$ and
$d\le u_i+b+\pre Xm$ are equivalent: if $u_i+b\ge d$ both hold, and otherwise
$\min(d,u_i+b)=u_i+b$. Hence $\cnt(m+1,X,Q_i)=\ind{d\le u_i+\pre X{m+1}}$.

Now let $X\subseteq\rng n$ with $d\le\card X$. The identity at the row $0<K$ and the length $n$,
with $Q_0=[1]$ and $u_0=0$, gives $\card{\runs1(n,X)}=\ind{d\le\card X}=1$.

(b) We first show that for every finite set $X\subseteq\N$, every row $i<K$ and every $m\in\N$
with $(\tau_i+m)\bmod(d+1)=d$ and $d\le u_i+\pre Xm$ we have $\cnt(m,X,Q_i)=1$, by induction on
$m$, for all rows $i<K$ at once. For $m=0$, $\pre X0=0$ gives $d\le u_i$ and the hypothesis gives
$\tau_i\bmod(d+1)=d$, so periodic consistency and \cref{lem:runs}(a) give
$\cnt(0,X,Q_i)=\wt(Q_i)=1$. For the length $m+1$ put $b=\ind{m\in X}$. The transition from $i$
with $b$ is valid, and $\tau_{i_b}=(\tau_i+1)\bmod(d+1)$. By \cref{lem:runs}(b) and~(c),
$\cnt(m+1,X,Q_i)=\cnt(m,X,Q_{i_b})$, and the induction hypothesis applies at the row $i_b<K$:
\[
(\tau_{i_b}+m)\bmod(d+1)=\bigl((\tau_i+1)\bmod(d+1)+m\bigr)\bmod(d+1)=(\tau_i+(m+1))\bmod(d+1)=d,
\]
and, by \cref{lem:prefix}(b), $d\le u_i+\pre X{m+1}=u_i+b+\pre Xm$, which gives
$d\le\min(d,u_i+b)+\pre Xm=u_{i_b}+\pre Xm$ as in part~(a).

Now let $X\subseteq\rng n$ with $d\le\card X$. The assertion at the row $0<K$ and the length $n$
applies, since $\tau_0=0$, $n\bmod(d+1)=d$ and $u_0+\pre Xn=\card X\ge d$, and with $Q_0=[1]$ it
gives $\card{\runs1(n,X)}=1$.
\end{proof}

%% file: sections/certificates.tex
This section proves part (c) of \cref{thm:main}. For $d=1,2,3$ the files
\path{B0029/Words/One.lean}, \path{B0029/Words/Two.lean} and \path{B0029/Words/Three/Data.lean} give
an automaton $M_d$ and a counting machine $\mathcal D_d$ by integer tables, and in degree three a time
coordinate $\tau$; the finitely many conditions of \cref{def:correct,def:ordinary} are verified by
evaluation (\cref{lem:finite}). By \cref{prop:counting}(a) this gives $\Hp(n,d,T(n,d))$ for $d=1,2$
and all $n\ge d$, and by \cref{prop:counting}(b) for $d=3$ and the lengths $n\ge3$ with
$n\bmod4=3$. A lifting from one degree to the next (\cref{lem:lifting}) supplies the remaining
lengths in degree three, and the section closes with the three degrees together.

\subsection{The finite verification}\label{sec:certificates-finite}

The sizes of the certificates are as follows; $\Lambda$ and $K$ are the exclusive bounds on the states
and rows that are tested, and $o$ is the offset.
\begin{center}
\begin{tabular}{ccccc}
$d$ & $\Lambda$ & $K$ & offset $o$ & test\\\hline
$1$ & $19$ & $12$ & $1$ & ordinary\\
$2$ & $522$ & $715$ & $2$ & ordinary\\
$3$ & $21{,}278$ & $30{,}590$ & $3$ & periodic
\end{tabular}
\end{center}

\begin{lemma}\label{lem:finite}
Let $M_d$ and $\mathcal D_d$, for $d=1,2,3$, be the automata and counting machines of the tables of
\path{B0029/Words/One.lean}, \path{B0029/Words/Two.lean} and \path{B0029/Words/Three/Data.lean},
and $\tau$ the time coordinate of the last of these.
\begin{enumerate}[label=(\alph*)]
\item $M_1$ is correct for $1$, $19$ and $1$, and $\mathcal D_1$ is an ordinary certificate for $M_1$, $1$
and $12$.
\item $M_2$ is correct for $2$, $522$ and $2$, and $\mathcal D_2$ is an ordinary certificate for $M_2$, $2$
and $715$.
\item $M_3$ is correct for $3$, $21{,}278$ and $3$, and $\mathcal D_3$ is a periodic certificate for $M_3$,
$\tau$, $3$ and $30{,}590$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each condition of \cref{def:correct,def:ordinary} at a fixed state or row is a decidable statement
about the integers read from the tables, and the corresponding Boolean value is evaluated. The
conditions that do not depend on a state are the following. At the state $1$ of $M_d$ the
potentials are $(l(1),w(1))=(1,1)$, $(2,4)$ and $(3,12)$ for $d=1,2,3$, which satisfy
$d\le l(1)$ and $d(d\tm1)+d\le w(1)$; the bounds satisfy $1<\Lambda$ and $0<K$; the row $0$ of $\mathcal D_d$
has $Q_0=[1]$ and $u_0=0$, and in degree three $\tau(0)=0$. The remaining conditions are the
safety of every state $j<\Lambda$ and the consistency (in degree three the periodic consistency) of
every row $i<K$. For each state $j$ the test of safety checks the acceptance implication and, for
each of the labels $0$, $1$ and $\free$, that the destination is $0$ or is smaller than $\Lambda$ and
satisfies the two inequalities of a passing step. For each row $i$ the test computes $\wt(Q_i)$,
compares it with $\ind{d\le u_i}$ (in degree three: checks $\wt(Q_i)=1$ when $d\le u_i$ and
$\tau(i)\bmod4=3$), and for each bit $b$ forms the list $\adv bQ_i$ from the destinations of the
entries of $Q_i$, deleting zeros, and checks that $i_b<K$, that $u_{i_b}=\min(d,u_i+b)$, that
$\adv bQ_i$ is a permutation of $Q_{i_b}$ and, in degree three, that
$\tau(i_b)=(\tau(i)+1)\bmod4$.
\end{proof}

\subsection{Lifting and the small degrees}\label{sec:certificates-lifting}

\begin{lemma}\label{lem:lifting}
Let $d\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $n,q,s\in\N$. If $\Hp(n,d+1,q)$, $\Hp(n,d,s)$ and $q\le s+1$, then $\Hp(n+1,d+1,q)$.
\item Suppose that $\Hp(m,d,T(m,d))$ for every $m\ge d$, and that $\Hp(m,d+1,T(m,d+1))$ for
every $m\ge d+1$ with $m\bmod(d+2)=d+1$. Then $\Hp(n,d+1,T(n,d+1))$ for every $n\ge d+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\Prt(n,d+1,q,P)$ and $\Prt(n,d,s,R)$, and let $R^+$ be the set of the pairs
$(B\cup\{n\},U\cup\{n\})$ with $(B,U)\in R$. We show $\Prt(n+1,d+1,q,P\cup R^+)$. All bottoms and
tops of pairs of $P$ and $R$ lie in $\rng n$ and therefore do not contain $n$. Hence the pairs of
$P$ satisfy condition~(i) of \cref{def:partition} for $n+1$, $d+1$ and $q$, and so do the pairs of
$R^+$: for $(B,U)\in R$, $\card{B\cup\{n\}}=\card B+1\ge d+1$,
$B\cup\{n\}\subseteq U\cup\{n\}\subseteq\rng{n+1}$ and $\card{U\cup\{n\}}=\card U+1\ge s+1\ge q$.
For condition~(ii), let $X\subseteq\rng{n+1}$ with $d+1\le\card X$. The interval of a pair of $P$
contains only sets without $n$, and the interval of a pair of $R^+$ only sets with $n$. If
$n\notin X$, then $X\subseteq\rng n$, and exactly one pair of $P$, hence of $P\cup R^+$, has $X$
in its interval. If $n\in X$, then $X\setminus\{n\}\subseteq\rng n$ has at least $d$ elements,
and for $(B,U)\in R$, since $n\notin B$ and $n\notin U$, we have
$B\cup\{n\}\subseteq X\subseteq U\cup\{n\}$ if and only if $B\subseteq X\setminus\{n\}\subseteq U$.
Exactly one $(B,U)\in R$ satisfies the latter, so the pairs of $P\cup R^+$ whose interval contains
$X$ are exactly the one pair $(B\cup\{n\},U\cup\{n\})$.

(b) By induction on $n$; the case $n=0$ does not satisfy $n\ge d+1$. Let $n+1\ge d+1$, so that
$d\le n$. If $d+2$ divides $n-d$, say $n-d=(d+2)k$, then $n+1=(d+1)+(d+2)k$ and
$(n+1)\bmod(d+2)=d+1$; the second hypothesis gives the assertion for $n+1$. Otherwise
$n\ge d+1$, since $n=d$ would give $n-d=0$, which $d+2$ divides. As $d+2$ does not divide $n-d=(n-(d+1))+1$,
\[
T(n+1,d+1)=d+1+\fl{\frac{n-d}{d+2}}=d+1+\fl{\frac{n-(d+1)}{d+2}}=T(n,d+1),
\]
and since a larger divisor gives a smaller quotient,
$T(n+1,d+1)\le d+1+\fl{(n-d)/(d+1)}=T(n,d)+1$. The induction hypothesis gives
$\Hp(n,d+1,T(n,d+1))$, the first hypothesis gives $\Hp(n,d,T(n,d))$, and part~(a) with
$q=T(n+1,d+1)$ and $s=T(n,d)$ gives $\Hp(n+1,d+1,T(n+1,d+1))$.
\end{proof}

We collect the three degrees. For $n\ge1$, $T(n,1)=1+\fl{(n-1)/2}=\fl{(n+1)/2}$, and
\cref{lem:finite}(a) with \cref{prop:counting}(a) gives $\Hp(n,1,\fl{(n+1)/2})$. For $n\ge2$,
\cref{lem:finite}(b) with \cref{prop:counting}(a) gives $\Hp(n,2,T(n,2))$. By \cref{lem:lifting}(b)
with $d=2$, whose first hypothesis is the case of degree two, $\Hp(n,3,T(n,3))$ holds for every
$n\ge3$ as soon as $\Hp(m,3,T(m,3))$ holds for every $m\ge3$ with $m\bmod4=3$; for such $m$,
\cref{lem:finite}(c) with \cref{prop:counting}(b) gives it. Hence $\Hp(n,3,T(n,3))$ for every
$n\ge3$, and $\Hp(n,d,T(n,d))$ for all $n,d\in\N$ with $1\le d\le3$ and $d\le n$, which is
part~(c) of \cref{thm:main}.

%% file: sections/schedules.tex
The constructions of \cref{sec:colours,sec:combining,sec:estimates,sec:linear,sec:scaled} assign
upper ends to sets of colours rather than to sets of points. The colours are the elements of a range
$\rng p$, and the target of a set of colours depends on its size: a set of $a$ colours asks for $e_a$
further colours. This section introduces the schedules that fix these targets and proves the
comparability of \cref{lem:comparability} for targets that vary with the size. The upper ends are the
sets $\upq{A}$ of \cref{def:selection}, formed on the ground set $\rng p$ with a target that depends
on $\card A$; \cref{prop:colour-comparability} is the only result of this section used later.

\begin{definition}\label{def:schedule}
A \emph{schedule} $G$ consists of a number $p\in\N$, its \emph{modulus}, and a function
$e\colon\N\to\N$, $a\mapsto e_a$, its \emph{extra}, such that
\begin{enumerate}[label=(\roman*)]
\item $0<p$;
\item $e_b\le e_a$ for all $a\le b$;
\item $a+e_a\le b+e_b$ for all $a\le b$;
\item $a+e_a+ae_a\le p$ for every $a$ with $0<e_a$;
\item $a(e_a+2)\le p+1$ for all $a<b$ with $0<e_b$ and $e_b=e_a$.
\end{enumerate}
We also write the schedule as the pair $(p,e)$. For a schedule $G$ and $a\in\N$ we write $t_a=a+e_a$ for the \emph{target} of size $a$ and
$c_a=p\tm t_a$.
\end{definition}

\begin{lemma}\label{lem:schedule}
Let $a,b,i,u,v\in\N$, and in (a) and (b) let $G$ be a schedule with modulus $p$ and extra $e$.
\begin{enumerate}[label=(\alph*)]
\item If $0<e_a$, then $t_a+ae_a\le p$.
\item If $a<b$ and $0<e_b$, then
\begin{equation}\label{eq:schedule-pair}
c_b+(e_b+1)a\le 2c_a+(b-a)e_b.
\end{equation}
\item If $0<a\le b$ and $u\le v$, then $\rc{u,b}(i)\le\rc{v,a}(i)$.
\item If $0<a$, $i\le a$ and $u\le v$, then $\rc{v,a}(i)\le\rc{u,a}(i)+(v-u)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is condition (iv) of \cref{def:schedule}, since $t_a+ae_a=a+e_a+ae_a$.

For (b), condition (ii) gives $e_a\ge e_b>0$, condition (iii) gives $t_a\le t_b$, and part (a) gives
$t_a+ae_a\le p$ and $t_b+be_b\le p$. In particular $c_a=p-t_a$ and $c_b=p-t_b$ are ordinary
differences, $c_b\le c_a$ and $ae_a\le c_a$. Suppose first that $e_b<e_a$. Then $e_b+1\le e_a$, so
$(e_b+1)a\le ae_a\le c_a$, and
\[
c_b+(e_b+1)a\le c_a+c_a\le 2c_a+(b-a)e_b .
\]
Otherwise $e_b=e_a$; write $e$ for this common value and $h=b-a\ge1$. Condition (v) gives
$ae+2a\le p+1$, and $e\le he$ because $h\ge1$. The difference of the two sides of
\eqref{eq:schedule-pair} is
\[
2(p-a-e)+he-\bigl(p-(a+h+e)+(e+1)a\bigr)=(p+1-ae-2a)+(he-e)+(h-1),
\]
and each of the three terms on the right is at least $0$. This proves (b).

For (c), \cref{lem:rounded}(e) gives $\rc{u,b}(i)\le\rc{u,a}(i)$ for $0<a\le b$. Since $ui\le vi$, the
quotients satisfy $\fl{ui/a}\le\fl{vi/a}$, so $\rc{u,a}(i)\le\rc{v,a}(i)$.

For (d), $(v-u)i\le(v-u)a$ gives $vi=ui+(v-u)i\le ui+(v-u)a$. Dividing by $a>0$,
\[
\fl{vi/a}\le\fl{(ui+(v-u)a)/a}=\fl{ui/a}+(v-u),
\]
and adding $i$ to both sides gives (d).
\end{proof}

The next lemma replaces \cref{lem:strict}(a) when the two sets have different
sizes, whose targets may differ. It is the inequality that the first case of the proof of
\cref{lem:comparability}(a) needs when $A$ and $B$ have the parameters $c_a$ and $c_b$ in place
of $c$, and $e_b$ takes the place of $q-b$. For $j<v$ its proof compares the growth of
$\rc{c_b,b}$ over $t=v-j$ steps with that of $\rc{c_a,a}$ over $t+1$ steps, and this is where
condition (v) of \cref{def:schedule} enters, through \eqref{eq:schedule-pair}.

\begin{lemma}\label{lem:varying}
Let $G$ be a schedule with extra $e$, and let $a,b,i,j,u,v\in\N$ with $0<a<b$, $0<e_b$, $j\le v$
and $i+(v-j)<u$. Then
\[
\rc{c_a,a}(i)+\rc{c_b,b}(v)+e_b<\rc{c_a,a}(u)+\rc{c_b,b}(j).
\]
\end{lemma}

\begin{proof}
Write $F=\rc{c_a,a}$ and $F'=\rc{c_b,b}$. Condition (ii) of \cref{def:schedule} gives
$e_a\ge e_b>0$, and \cref{lem:schedule}(a) gives $ae_a\le c_a$. Since $i+(v-j)+1\le u$, monotonicity
(\cref{lem:rounded}(a)) gives $F(i+(v-j)+1)\le F(u)$.

Suppose first that $j=v$. By \cref{lem:rounded}(f) with $g=e_a$ (applicable since $0<a$ and
$ae_a\le c_a$), $F(i)+e_a+1\le F(i+1)$, and $F(i+1)\le F(u)$ by monotonicity. With
$e_b\le e_a$ this gives $F(i)+F'(v)+e_b\le F(i)+e_a+F'(j)<F(u)+F'(j)$.

Suppose now that $j<v$ and put $t=v-j\ge1$. Condition (iii) gives $t_a\le t_b$, hence $c_b\le c_a$.
By \cref{lem:schedule}(a), $be_b\le p-t_b=c_b$, so $e_b\le\fl{c_b/b}\le\fl{c_bt/b}$; put
$m=\fl{c_bt/b}$, so that $e_b\le m$. We show that
\[
F'(t)+e_b+2\le F(t+1).
\]
Since $F'(t)=t+m$ and $F(t+1)=t+1+\fl{c_a(t+1)/a}$, this is equivalent to
$m+e_b+1\le\fl{c_a(t+1)/a}$, that is, to $a(m+e_b+1)\le c_a(t+1)$. First, $mb\le c_bt$ and
$mb=ma+(b-a)m\ge ma+(b-a)e_b$, so
\[
ma+(b-a)e_b\le c_bt .
\]
Second, \eqref{eq:schedule-pair} gives $c_b+(e_b+1)a\le2c_a+(b-a)e_b$. Adding the two inequalities
and cancelling $(b-a)e_b$ gives $am+a(e_b+1)\le c_b(t-1)+2c_a$, and $c_b(t-1)\le c_a(t-1)$ gives
\[
a(m+e_b+1)\le c_a(t-1)+2c_a=c_a(t+1).
\]
This proves $F'(t)+e_b+2\le F(t+1)$. By superadditivity and subadditivity (\cref{lem:rounded}(c) and (d), the
latter for the denominator $b>0$),
\[
F(i)+F(t+1)\le F(i+t+1),\qquad F'(v)=F'(j+t)\le F'(j)+F'(t)+1 .
\]
Combining these with $F'(t)+e_b+2\le F(t+1)$ and with $F(i+t+1)\le F(u)$,
\[
F(i)+F'(v)+e_b\le F(i)+F'(j)+F'(t)+e_b+1\le F(i)+F(t+1)+F'(j)-1\le F(u)+F'(j)-1,
\]
which is the assertion.
\end{proof}

\begin{definition}\label{def:colour-upper}
Let $G$ be a schedule with modulus $p$ and extra $e$. For a finite set $A\subseteq\N$ with $a=\card A$
let $\upat{A}$ be the set $\upq{A}$ of \cref{def:selection} formed with $p$ in place of $n$ and $t_a$
in place of $q$. Thus $\upat{A}=\up{A}$, formed with $p$ and $t_a$ in place of $n$ and $q$, if
$a<t_a$, that is, if $0<e_a$, and $\upat{A}=A$ otherwise.
\end{definition}

The next proposition extends \cref{lem:comparability}(b) to targets that vary with the size.

\begin{proposition}\label{prop:colour-comparability}
Let $G$ be a schedule with modulus $p$ and extra $e$, and let $A,B\subseteq\N$ be finite.
\begin{enumerate}[label=(\alph*)]
\item $A\subseteq\upat{A}$.
\item If $A\subseteq\rng p$, then $\upat{A}\subseteq\rng p$.
\item If $A\subseteq\rng p$ and $0<a$, then $a+e_a\le\card{\upat{A}}$.
\item If $A\subseteq\rng p$, $B\subseteq\rng p$, $a\le b$, $A\subseteq\upat{B}$ and
$B\subseteq\upat{A}$, then $A\subseteq B$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (a) is $A\subseteq\upq{A}$ (\cref{prop:criterion}(a)). For (b), if $0<e_a$ then
$\upat{A}=\up{A}\subseteq\rng p$ by \cref{prop:available}(b), and otherwise $\upat{A}=A$.

For (c), suppose first $0<e_a$. Then $t_a\le t_a+ae_a\le p$ by \cref{lem:schedule}(a) and
$a<t_a$, so $\upat{A}=\up{A}$ and \cref{prop:available}(f), applied with $p$ and $t_a$ in place of $n$
and $q$ to $A\subseteq\rng p$ with $0<a\le t_a\le p$, gives $t_a\le\card{\up{A}}$. If $e_a=0$,
then $a+e_a=a\le\card{\upat{A}}$ by (a).

For (d) we follow the proof of \cref{lem:comparability} on the ground set $\rng p$, with the
target $t_a$ for $A$ and $t_b$ for $B$. If $A\subseteq\rng p$, $0<a$ and $0<e_a$, then $A$ is
admissible (\cref{def:admissible}) for $p$ and $t_a$ in place of $n$ and $q$: indeed $a<t_a$, and
$a(t_a-a)=ae_a\le p-t_a$ by \cref{lem:schedule}(a).

Let $A,B$ be as in (d) and suppose that $A\not\subseteq B$. Then $A\ne\varnothing$, so $0<a$,
and $B\not\subseteq A$, since $B\subseteq A$ and $a\le b$ would give $A=B$. If $e_b=0$, then $\upat{B}=B$ and
$A\subseteq B$; if $e_a=0$, then $\upat{A}=A$ and $B\subseteq A$. Both are excluded, so $0<e_a$ and
$0<e_b$, $\upat{A}=\up{A}$ and $\upat{B}=\up{B}$ are formed with the targets $t_a$ and $t_b$, and
$A$ and $B$ are admissible for $p$ and their targets. If $a=b$, then $t_a=t_b\le p$, and
\cref{lem:comparability}(b) gives $A\subseteq B$, a contradiction.

Let now $a<b$, and let $x$ and $y$ be the least elements of $A\setminus B$ and $B\setminus A$. By
\cref{lem:schedule}(a) and condition (iii) of \cref{def:schedule}, $t_a\le t_b\le p$, so
$c_b\le c_a$. Write $\slk{A}$ and $\slk{B}$ for the slacks of \cref{def:upper-end} formed with $p$
and $t_a$, respectively $p$ and $t_b$, in place of $n$ and $q$; the parameter $c=n\tm q$ of the
rounded count becomes $c_a$, respectively $c_b$, and \cref{prop:available}(c) gives
\[
\slk{A}(w)=p+w-\rc{c_a,a}(\pre Aw),\qquad \slk{B}(w)=p+w-\rc{c_b,b}(\pre Bw)\qquad(w\in\N).
\]
Since $x\in A\setminus B$ and $A\subseteq\up{B}$, the point $x$ lies in the extension of $B$:
$\slk{B}(w)\le\slk{B}(x)$ for $w\le x$ and $\slk{B}(w)\le\slk{B}(x)+e_b$ for $w\le p$. Likewise
every $z\in B\setminus A$ lies in the extension of $A$: $\slk{A}(w)\le\slk{A}(z)$ for $w\le z$ and
$\slk{A}(w)\le\slk{A}(z)+e_a$ for $w\le p$. These are the conditions of the proof of
\cref{lem:comparability}(a) with $p$, $e_b$ and $e_a$ in place of $n$, $q-b$ and $q-a$, and its
two cases go through unchanged except at two inequalities.

Suppose first that some point of $B\setminus A$ exceeds $x$, let $z$ be the least one, and put
$i=\pre Ax$, $j=\pre Bx$, $u=\pre Az$ and $v=\pre Bz$. As there, every $w\in B$ with $x\le w<z$
lies in $A$, and \cref{lem:prefix}(e) gives $j\le v$ and $i+(v-j)<u$. In place of
\cref{lem:strict}(a), \cref{lem:varying} gives
\[
\rc{c_a,a}(i)+\rc{c_b,b}(v)+e_b<\rc{c_a,a}(u)+\rc{c_b,b}(j).
\]
The conditions at $z$ with $w=x$ and at $x$ with $w=z\le p$ give
$\rc{c_a,a}(u)-\rc{c_a,a}(i)\le z-x\le\rc{c_b,b}(v)-\rc{c_b,b}(j)+e_b$, a contradiction.

Suppose now that no point of $B\setminus A$ exceeds $x$. As there, every $w\in B$ with $x\le w$ lies in $A$, $y\le x$, and $A$ and $B$ agree
below $y$, so that $\pre Ay=\pre By$ by \cref{lem:prefix}(d), and \cref{lem:prefix}(a) and (f)
give $\pre Ax\le a$ and $\pre Ax+(b-a)<\pre Bx$. Write $w_0=\pre Ay$. Since $be_b\le c_b$ by \cref{lem:schedule}(a),
\cref{lem:strict}(b) with $c=c_b$ and $g=e_b$ gives
\[
\rc{c_b,a}(\pre Ax)+(b-a)+e_b<\rc{c_b,b}(\pre Bx).
\]
The conditions at $y$ with $w=x\le p$ and at $x$ with $w=y\le x$, added as there, give
$\rc{c_b,b}(\pre Bx)\le\rc{c_a,a}(\pre Ax)+e_a+\rc{c_b,b}(w_0)-\rc{c_a,a}(w_0)$. In place of
\cref{lem:rounded}(e), which keeps one parameter $c$, \cref{lem:schedule}(c) and (d) with
$c_b\le c_a$ and $\pre Ax\le a$ give
\[
\rc{c_b,b}(w_0)\le\rc{c_a,a}(w_0),\qquad
\rc{c_a,a}(\pre Ax)\le\rc{c_b,a}(\pre Ax)+(c_a-c_b),
\]
and $c_a-c_b=t_b-t_a=(b-a)+e_b-e_a$. Hence
$\rc{c_b,b}(\pre Bx)\le\rc{c_b,a}(\pre Ax)+(b-a)+e_b$, a contradiction. So $A\subseteq B$.
\end{proof}

%% file: sections/colours.tex
Throughout this section $G$ is a schedule with modulus $p$ and extra $e$ (\cref{def:schedule}), and
$\upat{A}$ is the set of \cref{def:colour-upper}. A colouring of points is an arbitrary function
$c\colon\N\to\N$. For a finite input $X\subseteq\N$ the selection below chooses a set of colours
$A$ from the colours that occur in $X$, by the same recursion on size as \cref{def:selection} but
with the size test applied to the points of $X$ whose colours lie in $A$. \Cref{lem:colour-selection}
shows that a selected set exists and is unique in the sense needed later, and \cref{lem:few-classes}
shows that for each fixed $A\subseteq\rng p$, among inputs representing every colour of $A$, the
selection tests at $A$ and its predecessors are determined by the input on fewer than $d$ colour
classes. Both are used in \cref{sec:combining}.

\begin{definition}\label{def:colour-selection}
Let $c\colon\N\to\N$ and let $X,A,B\subseteq\N$ be finite. Put
\[
\col{X}=c[X]=\{c(x):x\in X\},\qquad \fib XA=\{x\in X:c(x)\in A\}.
\]
Write $B\prec A$ if $b<a$, $B\subseteq A$ and $A\subseteq\upat{B}$. For $d\in\N$ the
\emph{selection} $\sel X$ for the input $X$ is the predicate on finite sets $A\subseteq\N$ defined by
recursion on $a$: $\sel X(A)$ holds if $d\le\card{\fib XA}$ and no finite set $B$ with $B\prec A$
satisfies $\sel X(B)$. The relation $\prec$ depends on $G$, and $\sel X$ depends on $G$, $c$ and $d$.
\end{definition}

\begin{lemma}\label{lem:colour-selection}
Let $c\colon\N\to\N$, $d\in\N$, and let $X\subseteq\N$ be finite.
\begin{enumerate}[label=(\alph*)]
\item If $A\subseteq\N$ is finite and $A\subseteq\col X$, then $a\le\card{\fib XA}$.
\item If $d\le\card X$, then there is a finite set $A$ with $\sel X(A)$, $A\subseteq\col X$ and
$\col X\subseteq\upat{A}$.
\item If $A,B\subseteq\rng p$, $\sel X(A)$, $\sel X(B)$, $A\subseteq\upat{B}$ and
$B\subseteq\upat{A}$, then $A=B$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), every $i\in A$ is the colour of a point of $\fib XA$, so $a\le\card{c[\fib XA]}\le
\card{\fib XA}$.

Part (b) is the selection principle. Since $\fib X{\col X}=X$, the size test holds at $\col X$.
Either $\sel X(\col X)$ holds, and $A=\col X$ works because $\col X\subseteq\upat{\col X}$
(\cref{prop:colour-comparability}(a)); or the definition of $\sel X(\col X)$ fails at a set
$B\prec\col X$ with $\sel X(B)$, and $A=B$ works because $B\subseteq\col X\subseteq\upat{B}$.

Part (c) is comparability. Let $a\le b$; the other case is symmetric. Then
\cref{prop:colour-comparability}(d) gives $A\subseteq B$. If $a<b$, then $A\prec B$, since $A\subseteq B$ and
$B\subseteq\upat{A}$, and $\sel X(A)$ contradicts $\sel X(B)$; hence $a=b$ and $A=B$.
\end{proof}

\begin{definition}\label{def:determined}
Let $c\colon\N\to\N$, $d\in\N$, and let $X,Y,A,J\subseteq\N$ be finite. The inputs $X$ and $Y$
\emph{select alike at} $A$ if $\sel X(A)\iff\sel Y(A)$ and $\sel X(B)\iff\sel Y(B)$ for every finite
$B$ with $B\prec A$. The set $J$ is a \emph{determining set} for $A$ if any two finite sets $X,Y$
with $A\subseteq\col X$, $A\subseteq\col Y$ and
\[
x\in X\iff x\in Y\qquad\text{for every }x\in\N\text{ with }c(x)\in J
\]
select alike at $A$.
\end{definition}

\begin{lemma}\label{lem:few-classes}
Let $c\colon\N\to\N$, let $0<d$, and let $A\subseteq\rng p$ be finite. Then there is a set
$\fixd A\subseteq A$ with $\card{\fixd A}<d$ that is a determining set for $A$.
\end{lemma}

\begin{proof}
We use induction on $A$ with respect to strict inclusion: assume the assertion for every strict
subset of $A$ (each of which lies in $\rng p$). Call a set $B$ with $B\prec A$ a predecessor of
$A$; every predecessor is a subset of $A$, so there are finitely many. The argument rests on the
fact, shown below, that every predecessor of $A$ other than a largest one $B$ is a predecessor of
$B$. A determining set for $B$ therefore fixes the selection at all predecessors of $A$, and the
selection at $A$ itself then needs further classes only when $a<d$, where all of $A$ is used.

We first find $J\subseteq A$ with $\card J<d$ such that any two finite sets $X,Y$ with
$A\subseteq\col X$, $A\subseteq\col Y$ that agree at every point $x$ with $c(x)\in J$ satisfy
$\sel X(B)\iff\sel Y(B)$ for every predecessor $B$ of $A$. If $A$ has no predecessor, $J=\varnothing$
does this, since $0<d$. Otherwise choose a predecessor $B$ of largest size. Then $B\subseteq A$ and
$b<a$, so $B$ is a strict subset of $A$, and the induction hypothesis gives a determining set
$\fixd B\subseteq B$ for $B$ with $\card{\fixd B}<d$; put $J=\fixd B$, a subset of $A$. Let $X,Y$
be as above. Since $B\subseteq A$, also $B\subseteq\col X$ and $B\subseteq\col Y$, so $X$ and $Y$
select alike at $B$. Let $B'$ be any predecessor of $A$. Then $\card{B'}\le b$ by the choice of $B$,
and $B'\subseteq A\subseteq\upat{B}$ and $B\subseteq A\subseteq\upat{B'}$, where $B,B'\subseteq\rng p$.
\Cref{prop:colour-comparability}(d) gives $B'\subseteq B$. If $\card{B'}=b$, then $B'=B$, and
$\sel X(B')\iff\sel Y(B')$ holds. If $\card{B'}<b$, then $B'\prec B$, since $B'\subseteq B$ and
$B\subseteq A\subseteq\upat{B'}$, and again $\sel X(B')\iff\sel Y(B')$, because $X$ and $Y$ select
alike at $B$.

Suppose now that $d\le a$; we show that $J$ is a determining set for $A$. Let $X,Y$ be as in
\cref{def:determined} for $J$. By \cref{lem:colour-selection}(a),
$d\le a\le\card{\fib XA}$ and $d\le a\le\card{\fib YA}$, so the size tests in the definitions of
$\sel X(A)$ and $\sel Y(A)$ both hold. Hence $\sel X(A)$ holds if and only if no predecessor $B$
satisfies $\sel X(B)$, and by the property of $J$ this holds if and only if no predecessor $B$
satisfies $\sel Y(B)$, that is, if and only if $\sel Y(A)$. Together with the property of $J$ at the
predecessors, $X$ and $Y$ select alike at $A$, and $\fixd A=J$ satisfies the lemma.

Suppose finally that $a<d$; we take $\fixd A=A$, so that $\card{\fixd A}<d$. Let $X,Y$ be finite sets
with $A\subseteq\col X$, $A\subseteq\col Y$ that agree at every point whose colour lies in $A$. Since
$J\subseteq A$, they agree at every point whose colour lies in $J$, so $\sel X(B)\iff\sel Y(B)$ for
every predecessor $B$ of $A$. Moreover $\fib XA=\fib YA$, since a point $x$ with $c(x)\in A$ lies
in $X$ if and only if it lies in $Y$. Hence the size tests for $\sel X(A)$ and $\sel Y(A)$
coincide, and so do the conditions on the predecessors; thus $\sel X(A)\iff\sel Y(A)$, and $X$ and
$Y$ select alike at $A$.
\end{proof}

%% file: sections/combining.tex
This section turns the selection of \cref{sec:colours} into a partition. A colouring divides
$\rng n$ into classes indexed by the colours $\rng p$. Inside each class a local choice of intervals,
obtained from the degree-one case of part (c) of \cref{thm:main}, is fixed once and for all. For an input
$X$ with selected colour set $A$ the interval $\Ivl(X,A)$ is assembled class by class: it keeps $X$
unchanged in the classes of a determining set of $A$, uses the local choice in the other classes of
$A$, admits the whole class for the colours of $\upat{A}\setminus A$ and nothing elsewhere.
\Cref{prop:stability} shows that these intervals form a partition as soon as their tops are large
enough; \cref{sec:estimates} bounds the tops.

\begin{definition}\label{def:interval-fn}
Let $S\subseteq\N$ be finite. A function $f$ from the finite subsets of $\N$ to intervals
(\cref{def:partition}) is an \emph{interval function} on $S$ if the following hold, where
$f(X)=(L_X,U_X)$.
\begin{enumerate}[label=(\roman*)]
\item For every nonempty $X\subseteq S$: $X\in\ivl{L_X}{U_X}$, $L_X\ne\varnothing$,
$U_X\subseteq S$ and $\card S\le2\card{U_X}$.
\item For every nonempty $X\subseteq S$ and every finite $Y\subseteq\N$ with $Y\in\ivl{L_X}{U_X}$:
$f(Y)=f(X)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:local}
For every nonempty finite set $S\subseteq\N$ there is an interval function on $S$.
\end{lemma}

\begin{proof}
First let $S=\rng s$ with $0<s$. By part (c) of \cref{thm:main} with $d=1$ there is a family $P$
with $\Prt(s,1,T(s,1),P)$, and $T(s,1)=\fl{(s+1)/2}$ for $s\ge1$. Let $f(X)$ be the pair of $P$
that contains $X$ if $X\subseteq\rng s$ is nonempty, and arbitrary otherwise. For nonempty
$X\subseteq\rng s$ with $f(X)=(L,U)$, condition (i) of \cref{def:partition} gives
$L\ne\varnothing$, $U\subseteq\rng s$ and $s\le2\fl{(s+1)/2}\le2\card U$, which is (i). If
$Y\in\ivl LU$, then $Y\subseteq\rng s$ and $\card Y\ge\card L\ge1$, so $(L,U)$ is the unique pair
of $P$ containing $Y$ and $f(Y)=f(X)$, which is (ii).

For a general $S$ we transport $f$ along a bijection. Let $s=\card S$, which is positive since $S$ is nonempty, fix a bijection
$\varepsilon\colon S\to\rng s$, and extend $\varepsilon$ and $\varepsilon^{-1}$ by $0$ to maps
$\iota,\kappa\colon\N\to\N$. Then $X\mapsto\iota[X]$ and $X\mapsto\kappa[X]$ are mutually inverse
bijections, preserving inclusion and size, between the subsets of $S$ and those of $\rng s$. Let
$f$ be the interval function on $\rng s$ of the first step and put $g(X)=(\kappa[L],\kappa[U])$,
where $(L,U)=f(\iota[X])$. Property (i) for $g$ at a nonempty $X\subseteq S$ follows from (i) for
$f$ at $\iota[X]$ by applying $\kappa$, since $\card{\kappa[U]}=\card U$. For (ii) let
$\kappa[L]\subseteq Y\subseteq\kappa[U]$. Applying $\iota$ gives $L\subseteq\iota[Y]\subseteq U$,
so (ii) for $f$ gives $f(\iota[Y])=f(\iota[X])$, and hence $g(Y)=g(X)$.
\end{proof}

\begin{definition}\label{def:colouring}
Let $c\colon\N\to\N$ and $n\in\N$. For a finite set $X\subseteq\N$ and $i\in\N$ put
$X_i=\{x\in X:c(x)=i\}$, and write $\cls i=(\rng n)_i=\{x<n:c(x)=i\}$ for the \emph{colour
class} of $i$. For a function $v$ from $\N$ to the finite subsets of $\N$ put
\[
\operatorname{comb}(v)=\{x\in\rng n:x\in v(c(x))\}.
\]
Let $G$ be a schedule with modulus $p$ and extra $e$, and let $d,m\in\N$. A \emph{colouring} for
$G$, $n$, $d$ and $m$ consists of
\begin{enumerate}[label=(\roman*)]
\item a function $c\colon\N\to\N$ with $c[\rng n]\subseteq\rng p$ and $m\le\card{\cls i}$ for every
$i<p$;
\item a function $A\mapsto\fixd A$ on the finite subsets of $\N$ such that, for every
$A\subseteq\rng p$, $\fixd A\subseteq A$, $\card{\fixd A}<d$ and $\fixd A$ is a determining set for
$A$ (\cref{def:determined}, with this $G$, $c$ and $d$);
\item functions $f_i$, $i\in\N$, from the finite subsets of $\N$ to intervals such that $f_i$ is an
interval function on $\cls i$ for every $i<p$.
\end{enumerate}
For such a colouring and finite sets $X,A\subseteq\N$, the pair $(X,A)$ is \emph{assigned} if
$X\subseteq\rng n$, $A\subseteq\col X$, $\col X\subseteq\upat{A}$ and $\sel X(A)$, where $\col X$
and $\sel X$ are formed with $c$ (\cref{def:colour-selection}). The \emph{piece} of $(X,A)$ at
$i\in\N$ is the interval
\[
\Ivl_i(X,A)=\begin{cases}
(X_i,X_i)&\text{if }i\in\fixd A,\\
f_i(X_i)&\text{if }i\notin\fixd A\text{ and }i\in A,\\
(\varnothing,\cls i)&\text{if }i\notin\fixd A\text{, }i\notin A\text{ and }i\in\upat{A},\\
(\varnothing,\varnothing)&\text{if }i\notin\fixd A\text{, }i\notin A\text{ and }i\notin\upat{A}.
\end{cases}
\]
Writing $\Ivl_i(X,A)=(L^i,U^i)$, the \emph{combined interval} of $(X,A)$ is
\[
\Ivl(X,A)=\bigl(\operatorname{comb}(i\mapsto L^i),\ \operatorname{comb}(i\mapsto U^i)\bigr).
\]
\end{definition}

\begin{proposition}\label{prop:stability}
Let a colouring for a schedule $G$, for $n$, $d$ and $m$ be given, and let $X,Y,A,B\subseteq\N$ be
finite.
\begin{enumerate}[label=(\alph*)]
\item If $(X,A)$ is assigned and $Y\in\Ivl(X,A)$, then $(Y,A)$ is assigned and
$\Ivl(Y,A)=\Ivl(X,A)$.
\item If $(X,A)$ is assigned and $\Ivl(X,A)=(L,U)$, then $d\le\card L$.
\item If $(X,A)$ and $(Y,B)$ are assigned and $X\in\Ivl(Y,B)$, then $\Ivl(Y,B)=\Ivl(X,A)$.
\item Let $q\in\N$. If $q\le\card U$ for every assigned pair $(X,A)$, where $\Ivl(X,A)=(L,U)$, then
$\Hp(n,d,q)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first record eight assertions about the colour classes. Assertions (a) to (d) hold for every
$c\colon\N\to\N$, $n\in\N$ and finite $X,Y\subseteq\N$, and (e) to (h) for every assigned pair
$(X,A)$ of the given colouring, where $\Ivl_i(X,A)=(L^i,U^i)$ and $\Ivl(X,A)=(L,U)$.
\begin{enumerate}[label=(\alph*)]
\item If $X\subseteq Y$, then $X_i\subseteq Y_i$ for every $i$.
\item For every $i$, $X_i\ne\varnothing$ if and only if $i\in\col X$.
\item $X\subseteq Y$ if and only if $X_i\subseteq Y_i$ for every $i$.
\item If $v$ is a function from $\N$ to the finite subsets of $\N$ and $v(i)\subseteq\cls i$, then
$\operatorname{comb}(v)_i=v(i)$.
\item $A\subseteq\rng p$.
\item For every $i$: $X_i\in\ivl{L^i}{U^i}$, $U^i\subseteq\cls i$, and $L^i\ne\varnothing$ if $i\in A$.
\item For every $i$: $L_i=L^i$ and $U_i=U^i$.
\item $X\in\Ivl(X,A)$.
\end{enumerate}
Assertions (a) to (c) hold because every $x\in X$ lies in $X_{c(x)}$ and $X_i$ consists of the
points of $X$ of colour $i$. For (d), a point of $\operatorname{comb}(v)_i$ is a point $x<n$ with
$c(x)=i$ and $x\in v(i)$, and every point of $v(i)\subseteq\cls i$ is such a point. For (e),
$A\subseteq\col X\subseteq c[\rng n]\subseteq\rng p$ by condition (i) of \cref{def:colouring}. For
(f), $X_i\subseteq\cls i$ by (a), and we go through the four cases of the piece. The piece
$(X_i,X_i)$ at $i\in\fixd A$ contains $X_i$, and $X_i\ne\varnothing$ for $i\in A$ by (b). At
$i\in A\setminus\fixd A$ we have $i<p$ by (e) and $X_i\ne\varnothing$ by (b), so property (i) of
\cref{def:interval-fn} applies to $f_i(X_i)$. The piece $(\varnothing,\cls i)$ contains $X_i$. In
the last case $i\notin\upat A$, so $i\notin\col X$ and $X_i=\varnothing$ by (b). In the last two
cases $i\notin A$. Assertion (g) is (d) applied to $i\mapsto L^i$ and to $i\mapsto U^i$, whose
values lie in $\cls i$ by (f), and (h) follows from (f), (g) and (c).

For part (a), write $\Ivl_i(X,A)=(L^i,U^i)$ and $\Ivl(X,A)=(L,U)$, so $L\subseteq Y\subseteq U$. By
assertions (a) and (g), $L^i=L_i\subseteq Y_i\subseteq U_i=U^i$, that is,
$Y_i\in\ivl{L^i}{U^i}$ for every $i$. We check the four conditions of an assignment for $(Y,A)$.
First, $Y\subseteq U\subseteq\rng n$, since $\operatorname{comb}(v)\subseteq\rng n$ for every $v$.
Second, for $i\in A$ the bottom $L^i$ is nonempty by assertion (f) and contained
in $Y_i$, so $i\in\col Y$ by assertion (b); thus $A\subseteq\col Y$. Third, for
$i\in\fixd A$ the piece is $(X_i,X_i)$, so $Y_i=X_i$; hence $x\in X\iff x\in Y$ for every $x$ with
$c(x)\in\fixd A$, since such an $x$ lies in $X$ exactly if it lies in $X_{c(x)}$, and in $Y$ exactly
if it lies in $Y_{c(x)}$. As $A\subseteq\rng p$ by assertion (e), $\fixd A$ is a
determining set for $A$, and $A\subseteq\col X$, $A\subseteq\col Y$; so $X$ and $Y$ select alike
at $A$, and $\sel X(A)$ gives $\sel Y(A)$. Fourth, let $i\in\col Y$ and suppose $i\notin\upat{A}$.
Then $i\notin A$ by \cref{prop:colour-comparability}(a), and $i\notin\fixd A$ since
$\fixd A\subseteq A$; so the piece at $i$ is $(\varnothing,\varnothing)$ and $Y_i\subseteq\varnothing$,
contradicting $Y_i\ne\varnothing$ (assertion (b)). Hence $\col Y\subseteq\upat{A}$,
and $(Y,A)$ is assigned.

It remains to show $\Ivl_i(Y,A)=\Ivl_i(X,A)$ for every $i$; then $\Ivl(Y,A)=\Ivl(X,A)$ by
\cref{def:colouring}. If $i\in\fixd A$, both pieces are $(X_i,X_i)=(Y_i,Y_i)$. If $i\notin\fixd A$ and
$i\in A$, then $i<p$, $X_i\subseteq\cls i$ is nonempty and $Y_i\in f_i(X_i)$, so property (ii) of
\cref{def:interval-fn} gives $f_i(Y_i)=f_i(X_i)$. In the remaining cases the piece does not depend on
the input.

For part (b), let $\Ivl(X,A)=(L,U)$. By assertion (h), $L\subseteq X\subseteq U$, so
$L\in\Ivl(X,A)$, and part (a) shows that $(L,A)$ is assigned. In particular $\sel L(A)$ holds, so
$d\le\card{\fib LA}\le\card L$.

For part (c), part (a) applied to $(Y,B)$ and $X\in\Ivl(Y,B)$ shows that $(X,B)$ is assigned and
$\Ivl(X,B)=\Ivl(Y,B)$. Now $(X,A)$ and $(X,B)$ are both assigned, so $A,B\subseteq\rng p$ by
assertion (e), $\sel X(A)$ and $\sel X(B)$ hold, and
$A\subseteq\col X\subseteq\upat{B}$, $B\subseteq\col X\subseteq\upat{A}$.
\Cref{lem:colour-selection}(c) gives $A=B$, hence $\Ivl(Y,B)=\Ivl(X,B)=\Ivl(X,A)$.

For part (d), let $P$ be the set of the pairs $(L,U)$ with $L,U\subseteq\rng n$ such that
$(L,U)=\Ivl(X,A)$ for some assigned pair $(X,A)$; it is finite. We verify the two conditions of
\cref{def:partition}. Let $(L,U)=\Ivl(X,A)\in P$ with $(X,A)$ assigned. Then $d\le\card L$ by part (b),
$L\subseteq X\subseteq U$ by assertion (h), $U\subseteq\rng n$ by the definition
of $\operatorname{comb}$, and $q\le\card U$ by hypothesis. Now let $X\subseteq\rng n$ be finite
with $d\le\card X$. By \cref{lem:colour-selection}(b) there is $A$ with $\sel X(A)$,
$A\subseteq\col X$ and $\col X\subseteq\upat{A}$, so $(X,A)$ is assigned. Write
$\Ivl(X,A)=(L,U)$. Then $L\subseteq X\subseteq\rng n$ and $U\subseteq\rng n$, so
$\Ivl(X,A)\in P$, and $X\in\Ivl(X,A)$ by assertion (h). If a pair of $P$
contains $X$, it is $\Ivl(Y,B)$ for an assigned pair $(Y,B)$ with $X\in\Ivl(Y,B)$, and part (c) gives
$\Ivl(Y,B)=\Ivl(X,A)$. Hence $\Prt(n,d,q,P)$, and $\Hp(n,d,q)$ holds.
\end{proof}

%% file: sections/estimates.tex
This section bounds the size of the top of every interval $\Ivl(X,A)$ of an assigned pair, in
terms of $d$, $m$ and the extras $e_a$ of the schedule, and so turns \cref{prop:stability} into
partitions. The proof ends with the residue count, which supplies a colouring for every schedule $(p,e)$ and all $n,d,m$ with $0<d$, $0<m$ and $mp\le n$.
The two schedules of \cref{sec:linear,sec:scaled} are fed into this estimate.

Throughout, $(p,e)$ is a schedule and $c$ is the colour function of a colouring, with the notation
of \cref{def:colouring}. The second alternative in the hypothesis of \cref{prop:two-estimates} has
a free parameter $v$. The linear estimate of \cref{sec:linear} uses it with $v=d+1$ for every
$a>0$; the scaled estimate of \cref{sec:scaled} uses the first alternative for $a\le d$ and the
second with $v=2k+1$ for $a>d$.

\begin{proposition}\label{prop:two-estimates}
Let $(p,e)$ be a schedule and let $n,d,m,q\in\N$ with $2\le m$. Let a colouring for $(p,e)$ and
$n,d,m$ be given, and assume that for every $a\in\N$ with $0<a$
\[
q\le d+e_am
\qquad\text{or}\qquad
\text{there is }v\in\N\text{ with }(d\tm1)+v\le a+2e_a\text{ and }2q\le vm+2(d\tm1)+1 .
\]
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item For every assigned pair $(X,A)$, the top of $\Ivl(X,A)$ has at least $q$ elements.
\item $\Hp(n,d,q)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $(X,A)$ be assigned, let $U$ be the top of $\Ivl(X,A)$, and put $E=\upat A$, $a=\card A$,
$b=\card{\fixd A}$ and $g=\card{E\setminus A}$. We use the assertions (a) to (h) of the proof of
\cref{prop:stability}. By (e), $A\subseteq\rng p$, so $\fixd A\subseteq A$ and $b<d$ by
\cref{def:colouring}; in particular $d\ge1$, and $A\subseteq E\subseteq\rng p$ by
\cref{prop:colour-comparability}(a) and (b). By (g), $U_i$ is the top of the piece at $i$, and we
count the points of $U$ class by class. At $i\in\fixd A$ the piece has a nonempty bottom contained
in its top by (f), so $\card{U_i}\ge1$. At $i\in A\setminus\fixd A$ the piece is $f_i(X_i)$ with
$X_i\subseteq\cls i$ nonempty by (a) and (b), so $m\le\card{\cls i}\le2\card{U_i}$ by
\cref{def:colouring,def:interval-fn}. At $i\in E\setminus A$ the piece is $(\varnothing,\cls i)$,
so $\card{U_i}=\card{\cls i}\ge m$. Since the sets $U_i$ are disjoint,
\[
2\card U\ge\sum_{i\in E}2\card{U_i}\ge2b+(a-b)m+2gm .
\]
The selection $\sel X(A)$ gives $d\le\card{\fib XA}$; as $d\ge1$, $\fib XA$ and hence $A$ are nonempty, and $a>0$. By
\cref{prop:colour-comparability}(c), $a+e_a\le\card E=a+g$, so $e_a\le g$. We use the hypothesis
at $a$.

If $q\le d+e_am$: by (h), $\fib XA$ lies in the part of $U$ with colours in $A$, which therefore
has at least $d$ points; with the count on $E\setminus A$, $\card U\ge d+gm\ge d+e_am\ge q$.

If there is $v$ with $(d\tm1)+v\le a+2e_a$ and $2q\le vm+2(d\tm1)+1$: since $d\ge1$ these
differences are ordinary ones, and $e_a\le g$ gives $(d-1)+v\le a+2g$. Multiplying by $m$ and
using $2(d-1-b)\le m(d-1-b)$, which holds as $m\ge2$ and $b\le d-1$, we get
\[
2b+(a-b)m+2gm=2b+m(a+2g)-bm\ge2b+vm+m(d-1-b)\ge vm+2(d-1).
\]
With the count above, $2q\le vm+2(d-1)+1\le2\card U+1$, and $q\le\card U$ because $2q$ and
$2\card U$ are even.

(ii) By (i) and \cref{prop:stability}(d).

The residue count shows that the colouring assumed here exists whenever $0<d$, $0<m$ and
$mp\le n$: for every $i<p$ the points $i+jp$ with $j<m$ are distinct, lie in $\rng n$ and are
congruent to $i$ modulo $p$, so $c(x)=x\bmod p$, where $p>0$ by \cref{def:schedule}, satisfies condition (i) of \cref{def:colouring},
every class $\cls i$ with $i<p$ is nonempty and has an interval function by \cref{lem:local},
and \cref{lem:few-classes} gives the sets $\fixd A$; hence there is a colouring for $(p,e)$ and
$n,d,m$.
\end{proof}

The hypothesis of \cref{prop:two-estimates} is an upper bound on $q$, and the largest $q$ it
allows has a closed form.

\begin{corollary}\label{cor:two-bound}
Let $(p,e)$ be a schedule and $d,m\in\N$. For $a\in\N$ put
\[
\beta_a=\max\Bigl(d+e_am,\ (d\tm1)+\Fl{\frac{m\bigl((a+2e_a)\tm(d\tm1)\bigr)+1}2}\Bigr),
\]
and let $B$ be the least of the numbers $\beta_a$ with $a\ge1$.
\begin{enumerate}[label=(\roman*)]
\item For all $a,q\in\N$, the alternative in the hypothesis of \cref{prop:two-estimates} holds at
$a$ if and only if $q\le\beta_a$.
\item For every $q\in\N$, the hypothesis of \cref{prop:two-estimates} holds if and only if $q\le B$.
\item If $2\le m$ and a colouring for $(p,e)$ and $n,d,m$ is given, then for every assigned pair
$(X,A)$ the top of $\Ivl(X,A)$ has at least $B$ elements, and $\Hp(n,d,B)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Put $\delta=d\tm1$ and $w=(a+2e_a)\tm\delta$. If $\delta\le a+2e_a$, the numbers $v$ with
$\delta+v\le a+2e_a$ are those with $v\le w$, and $vm$ increases with $v$, so the second
alternative holds exactly when $2q\le wm+2\delta+1$, that is, when
$q\le\delta+\fl{(wm+1)/2}$. If $\delta>a+2e_a$, no $v$ exists, and $w=0$, so the second number
in $\beta_a$ is $\delta\le d+e_am$. In both cases the alternative holds exactly when $q\le\beta_a$.

(ii) By (i), since $q\le B$ means $q\le\beta_a$ for every $a\ge1$.

(iii) By (ii) and \cref{prop:two-estimates} with $q=B$.
\end{proof}

%% file: sections/linear.tex
\subsection{The linear estimate}\label{sec:linear}

This subsection applies the estimate of \cref{sec:estimates} to one schedule whose modulus is
quadratic in $d$ and whose extras fall by one at every second size. The result is a partition
with top size linear in $n$ for all $1\le d\le n$, and with it part (d) of \cref{thm:main}.

\begin{definition}\label{def:base-schedule}
Let $d\in\N$. The \emph{base modulus} of $d$ is $p=\fl{(d+1)(d+3)/2}$, and the \emph{base extra}
of $d$ is the function $a\mapsto e_a=d\tm\fl{a/2}$ on $\N$. The pair $(p,e)$ is the \emph{base
schedule} of $d$; by \cref{lem:base}(iii) it is a schedule in the sense of \cref{def:schedule}.
\end{definition}

\begin{lemma}\label{lem:base}
Let $d\in\N$, and let $p$ and $e$ be the base modulus and the base extra of $d$.
\begin{enumerate}[label=(\roman*)]
\item $d^2+4d+2\le 2p$.
\item For every $a\in\N$ with $0<e_a$ one has $a+e_a+ae_a\le p$.
\item $(p,e)$ is a schedule.
\item For all $n,m,q\in\N$ with $0<d$, $2\le m$, $mp\le n$ and $2q\le(d+1)m+2(d\tm1)+1$ one has
$\Hp(n,d,q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have $(d+1)(d+3)=d^2+4d+3$, and $2\fl{x/2}\ge x-1$ for every $x\in\N$, so
$2p\ge d^2+4d+2$.

(ii) Let $e_a>0$. Then $\fl{a/2}<d$ and $e_a=d-\fl{a/2}$, and $2\fl{a/2}\ge a-1$ gives
$2e_a+a\le2d+1$. Multiplying by $a+1$ and computing in the integers,
\[
2(a+e_a+ae_a)=(a+1)(2e_a+a)-a^2+a\le(a+1)(2d+1)-a^2+a=d^2+4d+2-(a-d-1)^2 .
\]
By (i) the right side is at most $2p$, so $a+e_a+ae_a\le p$.

(iii) We check the five conditions of \cref{def:schedule}. By (i), $2p\ge2$, so $p>0$. If
$a\le b$, then $\fl{a/2}\le\fl{b/2}$, so $e_b\le e_a$. Going from $a$ to $a+1$ raises
$\fl{a/2}$ by at most one, so $a+e_a=\max(a,\,a+d-\fl{a/2})$ does not decrease; hence
$a+e_a\le b+e_b$ for $a\le b$. The bound $a+e_a+ae_a\le p$ at positive extra is (ii). Finally let
$a<b$, $e_b>0$ and $e_b=e_a$. Then $\fl{a/2}=\fl{b/2}<d$; since $a<b$ this forces $a$ to be even
and $b=a+1$, so $2\fl{a/2}=a$ and $2e_a+a=2d$. Hence, in the integers,
\[
2a(e_a+2)=a(2e_a+4)=a(2d+4-a)=(d+2)^2-(a-d-2)^2\le d^2+4d+4\le 2p+2
\]
by (i), and $a(e_a+2)\le p+1$.

(iv) By (iii) and the residue count in the proof of \cref{prop:two-estimates}, applied with
$0<d$, $0<m$ and $mp\le n$, there is a colouring for $(p,e)$ and $n,d,m$. We apply \cref{prop:two-estimates}(ii) to it with $m\ge2$,
using for every $a>0$ the second alternative with $v=d+1$. Its second condition
$2q\le(d+1)m+2(d\tm1)+1$ is the hypothesis. For the first, $(d\tm1)+(d+1)=2d$ since $d>0$, and
$2d\le a+2e_a$: if $\fl{a/2}\le d$, then $a+2e_a=a+2d-2\fl{a/2}\ge2d$, and otherwise
$a\ge2\fl{a/2}\ge2d+2$. Hence $\Hp(n,d,q)$.
\end{proof}

\begin{definition}\label{def:linear-q}
For $n,d\in\N$ let $p$ be the base modulus of $d$ and put
\[
\lQ(n,d)=(d\tm1)+\Fl{\frac{(d+1)\fl{n/p}+1}{2}} .
\]
\end{definition}

\begin{proposition}\label{prop:rounded}
\begin{enumerate}[label=(\roman*)]
\item For all $n,d\in\N$ with $0<d$ and $d\le n$ one has $\Hp(n,d,\lQ(n,d))$.
\item For all $n,d\in\N$ one has $\fl{n/(d+3)}+\fl{(d\tm1)/2}\le\lQ(n,d)$.
\item For all $n,d\in\N$ with $0<d$ and $d\le n$ one has
$\Hp\bigl(n,d,\fl{n/(d+3)}+\fl{(d\tm1)/2}\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $p$ be the base modulus of $d$ and $m=\fl{n/p}$; then $mp\le n$, and $p>0$ by
\cref{lem:base}(i).

(i) If $m\ge2$, we apply \cref{lem:base}(iv) with $q=\lQ(n,d)$: since $2\fl{x/2}\le x$,
\[
2\lQ(n,d)=2(d\tm1)+2\Fl{\frac{(d+1)m+1}2}\le(d+1)m+2(d\tm1)+1 .
\]
Let $m<2$. Then $n<2p$, and $2p\le(d+1)(d+3)=d^2+4d+3$, so $n\le d^2+5d+2$. By
\cref{prop:targets}(d), applied with $0<d\le n$, we have $\Hp(n,d,T)$, and by \cref{prop:ceiling}(b)
it suffices to show $\lQ(n,d)\le T=d+\fl{(n-d)/(d+1)}$. If $m=0$, then
$\lQ(n,d)=(d\tm1)+\fl{1/2}=d-1\le T$. If $m=1$, then $\lQ(n,d)=(d-1)+\fl{(d+2)/2}=d+\fl{d/2}$, and
it remains to show $\fl{d/2}\le\fl{(n-d)/(d+1)}$, that is, $\fl{d/2}(d+1)\le n-d$. Here $p\le n$
because $mp\le n$, so \cref{lem:base}(i) gives $2n\ge2p\ge d^2+4d+2$, and therefore
\[
2\fl{d/2}(d+1)\le d(d+1)=d^2+d<d^2+2d+2\le2(n-d).
\]

(ii) Write $\delta=d\tm1$ and $Q=\lQ(n,d)$. We collect four inequalities: $n<(m+1)p$, because
$m=\fl{n/p}$ and $p>0$; $2p\le(d+3)(d+1)$; $2\delta+(d+1)m\le2Q$, because $2\fl{(x+1)/2}\ge x$; and
$d+1\le \delta+2$. Combining them,
\[
2n<2(m+1)p\le(d+3)\bigl((d+1)m+(d+1)\bigr)\le(d+3)\bigl((2Q-2\delta)+(\delta+2)\bigr),
\]
that is,
\[
2n+(d+3)\delta<2(d+3)(Q+1).
\]
Suppose that $Q+1\le\fl{n/(d+3)}+\fl{\delta/2}$. Multiplying by $2(d+3)$ and using
$(d+3)\fl{n/(d+3)}\le n$ and $2\fl{\delta/2}\le \delta$ we obtain
\[
2(d+3)(Q+1)\le2(d+3)\fl{n/(d+3)}+(d+3)\cdot2\fl{\delta/2}\le2n+(d+3)\delta,
\]
a contradiction. Hence $\fl{n/(d+3)}+\fl{\delta/2}\le Q$.

(iii) By (i) and (ii) and \cref{prop:ceiling}(b).
\end{proof}

For $1\le d\le n$ this gives $\lQ(n,d)\le\Dopt(n,d)$ (\cref{def:optimum}).

The next corollary determines the moduli that the base extra admits, and shows that the inequality
of \cref{prop:rounded}(ii) is an equality at $n=p-1$.

\begin{corollary}\label{cor:base-modulus}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $d,p\in\N$ with $1\le d$, and let $e$ be the base extra of $d$. Then $(p,e)$ is a schedule
if and only if $\fl{(d+2)^2/2}-1\le p$.
\item Let $d\in\N$, and let $p$ be the base modulus of $d$. Then
$\lQ(p-1,d)=\fl{(p-1)/(d+3)}+\fl{(d\tm1)/2}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Put $N=\fl{(d+2)^2/2}$. Let $(p,e)$ be a schedule, and put $a=2\fl{d/2}+1$. Then
$\fl{a/2}=\fl{d/2}<d$, so $e_a=d-\fl{d/2}>0$, and $(a+1)(e_a+1)$ is $(d+2)\cdot(d+2)/2$ for even $d$
and $(d+1)(d+3)/2$ for odd $d$, in both cases $N$. Condition (iv) of \cref{def:schedule} gives
$N-1=a+e_a+ae_a\le p$. Conversely, let $N-1\le p$. As $(d+2)^2\ge9$, $p\ge3>0$. Conditions (ii)
and (iii) do not involve $p$ and hold by the proof of \cref{lem:base}(iii). If $e_a>0$, then
$a+2e_a\le2d+1$ by the proof of \cref{lem:base}(ii), so $(a+1)+2(e_a+1)\le2d+4$ and
\[
8(a+1)(e_a+1)\le\bigl((a+1)+2(e_a+1)\bigr)^2\le4(d+2)^2;
\]
hence $(a+1)(e_a+1)\le N$ and $a+e_a+ae_a\le N-1\le p$, which is (iv). If $a<b$, $e_b>0$ and
$e_b=e_a$, the proof of \cref{lem:base}(iii) gives $2a(e_a+2)\le(d+2)^2$, so
$a(e_a+2)\le N\le p+1$, which is (v).

(b) By \cref{lem:base}(i), $p>0$, so $\fl{(p-1)/p}=0$ and $\lQ(p-1,d)=d\tm1$. If $d=2i$, then
$p-1=2i^2+4i=i(d+3)+i$; if $d=2i+1$, then $p-1=2i^2+6i+3=i(d+3)+(2i+3)$. In both cases the
remainder is less than $d+3$, so $\fl{(p-1)/(d+3)}=\fl{d/2}$, and
$\fl{d/2}+\fl{(d\tm1)/2}=d\tm1$.
\end{proof}

Part (iii) of \cref{prop:rounded} is part (d) of \cref{thm:main}. The next subsection replaces the fixed schedule by a
family with a free parameter, which gives the error bound of part (e).

%% file: sections/scaled.tex
\subsection{A tunable estimate and the uniform error}\label{sec:scaled}

The schedule of \cref{sec:linear} has a fixed modulus. This subsection introduces a family of
schedules with a free parameter $k$, subject to $2k+2\le d$, whose modulus $d(k+2)$ is linear in
$d$ and whose extras stay equal to $k$ up to size $d$. For $1\le d\le n$ this gives a $q$ with
$\Hp(n,d,q)$ and $d(T\tm q)\le5r+2d$; for $d\ge2$ it comes from a suitable choice of $k$ and of the
number $m$ of points per colour.

\begin{definition}\label{def:scaled-schedule}
Let $d,k\in\N$. The \emph{scaled extra} of $d$ and $k$ is the function
$a\mapsto e_a=k\tm\fl{(a\tm d)/2}$ on $\N$. If $2k+2\le d$, the \emph{scaled schedule} of $d$ and
$k$ is the pair $(d(k+2),e)$; by \cref{prop:scaled}(iii) it is a schedule in the sense of
\cref{def:schedule}.
\end{definition}

\begin{proposition}\label{prop:scaled}
Let $d,k\in\N$ with $2k+2\le d$, and let $e$ be the scaled extra of $d$ and $k$.
\begin{enumerate}[label=(\roman*)]
\item For every $a\in\N$ with $0<e_a$ one has $a+e_a+ae_a\le d(k+2)$.
\item For all $a,b\in\N$ with $a<b$, $0<e_b$ and $e_b=e_a$ one has $a(e_a+2)\le d(k+2)+1$.
\item The scaled schedule $(d(k+2),e)$ is a schedule.
\item For every $n\in\N$ with $d\le n$ one has $\Hp\bigl(n,d,d+k\fl{n/(d(k+2))}\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
In (i) and (ii) put $i=\fl{(a\tm d)/2}$, so that $e_a=k\tm i$; we compute in the integers.

(i) Since $e_a>0$ we have $i<k$ and $e_a+i=k$. From $a\tm d\le2i+1$ we get $a+1\le d+2i+2$.
Hence
\[
a+e_a+ae_a=(a+1)(e_a+1)-1\le(d+2i+2)(k+1-i)-1 ,
\]
and expanding the product,
\[
d(k+2)-\bigl((d+2i+2)(k+1-i)-1\bigr)=(d-2k-1)+i(d-2k)+2i^2 ,
\]
which is positive because $d\ge2k+2$. So $a+e_a+ae_a\le d(k+2)$.

(ii) Since $e_a=e_b>0$, the numbers $i$ and $\fl{(b\tm d)/2}$ are both less than $k$, and
equality of the two positive extras therefore gives equality of the two quotients; moreover
$e_a+i=k$. We claim $a\le d+2i$. This is clear if $a\le d$. If $a>d$, then $a-d$ and
$b-d$ lie in $\{2i,2i+1\}$ and $a<b$, so $a-d=2i$. If $i=0$, then $e_a=k$ and $a\le d$, so
$a(e_a+2)\le d(k+2)\le d(k+2)+1$. If $i\ge1$, then
\[
a(e_a+2)\le(d+2i)(k+2-i)\qquad\text{and}\qquad(d+2i)(k+2-i)-d(k+2)=i(2k+4-d-2i)\le i(2k+2-d)\le0,
\]
using $2i\ge2$ and $2k+2\le d$; so $a(e_a+2)\le d(k+2)\le d(k+2)+1$.

(iii) We check the five conditions of \cref{def:schedule}. The modulus $d(k+2)$ is positive since
$d\ge2$. If $a\le b$, then $\fl{(a\tm d)/2}\le\fl{(b\tm d)/2}$, so $e_b\le e_a$. Going from $a$
to $a+1$ raises $\fl{(a\tm d)/2}$ by at most one, so
$a+e_a=\max\bigl(a,\,a+k-\fl{(a\tm d)/2}\bigr)$ does not decrease, and $a+e_a\le b+e_b$ for
$a\le b$. The remaining two conditions are (i) and (ii).

(iv) We have $d>0$. Put $m=\fl{n/(d(k+2))}$, so that $m\,d(k+2)\le n$.

Let $m\ge2$. By (iii) and the residue count in the proof of \cref{prop:two-estimates} there is
a colouring for the scaled schedule and
$n,d,m$, and we apply \cref{prop:two-estimates}(ii) to it with $q=d+km$. Let $a>0$. If $a\le d$,
then $a\tm d=0$ and $e_a=k$, so the first alternative $q\le d+e_am$ holds with equality. If $a>d$,
we use the second alternative with $v=2k+1$. First, $(d-1)+(2k+1)=d+2k\le a+2e_a$: with
$i=\fl{(a-d)/2}$, if $i\le k$ then $a+2e_a=a+2k-2i\ge a+2k-(a-d)=d+2k$, and if $i>k$ then
$a\ge d+2i\ge d+2k+2$. Second, $2(d+km)\le(2k+1)m+2(d-1)+1$ is equivalent to $1\le m$. Hence
$\Hp(n,d,d+km)$.

Let $m<2$. Then $n<2d(k+2)=d(2k+4)\le d(d+2)$, so $n\le d^2+5d+2$, and \cref{prop:targets}(d)
gives $\Hp(n,d,T)$, applied with $0<d\le n$. By \cref{prop:ceiling}(b) it suffices
to show $km\le\fl{(n-d)/(d+1)}$, that is, $km(d+1)\le n-d$. This is clear if $m=0$. If $m=1$,
then $d(k+2)\le n$, and since $k\le d$,
\[
n-d\ge d(k+1)=dk+d\ge dk+k=k(d+1). \qedhere
\]
\end{proof}

For $1\le d\le n$ and every $k$ with $2k+2\le d$ this gives
$\Dopt(n,d)\ge d+k\fl{n/(d(k+2))}$ (\cref{def:optimum}).

The computations of \cref{prop:scaled}(i) and (ii) admit a smaller modulus and a weaker condition on $k$.

\begin{corollary}\label{cor:scaled-moduli}
Let $d,k\in\N$, and let $e$ be the scaled extra of $d$ and $k$.
\begin{enumerate}[label=(\alph*)]
\item If $2k+2\le d$, then $(d(k+2)-1,e)$ is a schedule.
\item If $2k+1\le d$, then $(d(k+2),e)$ is a schedule.
\end{enumerate}
\end{corollary}

\begin{proof}
Conditions (ii) and (iii) of \cref{def:schedule} hold by the proof of \cref{prop:scaled}(iii), which
does not use the bound on $k$. Let $i=\fl{(a\tm d)/2}$ as there. If $e_a>0$, that proof gives
$a+e_a+ae_a\le d(k+2)-\bigl((d-2k-1)+i(d-2k)+2i^2\bigr)$. If $a<b$, $0<e_b$ and $e_b=e_a$, it
gives $a\le d+2i$ and $e_a=k-i$, so $a(e_a+2)\le d(k+2)$ if $i=0$, and
$a(e_a+2)\le d(k+2)+i(2k+4-d-2i)$ if $i\ge1$.

(a) Here $d\ge2$, so $d(k+2)-1>0$; $(d-2k-1)\ge1$ gives (iv) for the modulus $d(k+2)-1$, and
$i(2k+4-d-2i)\le0$ gives $a(e_a+2)\le d(k+2)$, which is (v).

(b) Here $d\ge1$, so $d(k+2)>0$; $(d-2k-1)\ge0$ and $d-2k\ge1$ give (iv), and for $i\ge1$,
$i(2k+4-d-2i)\le i(3-2i)\le1$ gives (v).
\end{proof}

\begin{lemma}\label{lem:rounding}
Let $d,r\in\N$ with $2\le d$.
\begin{enumerate}[label=(\alph*)]
\item There are $k,m\in\N$ with
$2k+2\le d$, $m\,d(k+2)\le d+(d+1)r$ and $dr\le d(km)+5r+2d$.
\item There are $k,m\in\N$ with
$2k+2\le d$, $m\,d(k+2)\le d+(d+1)r$ and $2d\,(r\tm km)\le10r+3d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put
\[
c=\fl{r/d},\qquad u=r+1+c,\qquad m=\fl{2r/d}+1,\qquad t=\fl{u/m},\qquad k=t\tm2 ,
\]
so that $m>0$. Since $d>0$ we have the following five inequalities:
\begin{enumerate}[label=(\arabic*)]
\item $md\le2r+d$, because $\fl{2r/d}d\le2r$;
\item $2r<md$, because $2r<(\fl{2r/d}+1)d$;
\item $r<(c+1)d$, and $cd\le r$;
\item $c+1\le m$, because $\fl{r/d}\le\fl{2r/d}$;
\item $tm\le u<(t+1)m$, because $t=\fl{u/m}$ and $m>0$.
\end{enumerate}
From (5), (2) and (4), $2tm\le2u=2r+2+2c\le(md-1)+2+(2m-2)<(d+2)m$, and cancelling $m$ gives
$2t\le d+2$.

Next we show $dr\le d(km)+5r+2d$. Since $t\le k+2$, (5) gives $u<(k+3)m$, that is,
$r+c+2\le km+3m$. Multiplying by $d$ and using (1),
\[
dr+dc+2d\le dkm+3md\le dkm+6r+3d ,
\]
so, in the integers, $dr\le dkm+5r+2d+(r-dc-d)$, and $r-dc-d<0$ by (3).

If $t<2$, then $k=0$, and the inequality just shown reads $dr\le5r+2d$; the three conditions hold
with $k=m=0$. If $t\ge2$, then $k+2=t$, so $2k+2=2t-2\le d$; and by (5) and (3),
\[
m\,d(k+2)=d\,(mt)\le du=dr+d+dc\le dr+d+r=d+(d+1)r .
\]
Together with the inequality shown above, the three conditions hold with these $k$ and $m$.

(b) Write $r=dc+h$ with $c=\fl{r/d}$ and $h<d$, let $\varepsilon=\ind{d\le2h}$, and put
$m=2c+1+\varepsilon$ and $t=\fl{(r+1+c)/m}$. Then $md=2dc+d+\varepsilon d>2r$, since
$2h<d+\varepsilon d$, and $tm\le r+1+c<(t+1)m$. Hence
$2tm\le2r+2+2c\le md+2c+1<(d+2)m$, so $2t<d+2$. In the integers, $10r+3d=10dc+10h+3d$, and
$10h\ge5\varepsilon d$.

If $t<2$, take $k=m=0$; the first two conditions hold, and $r+1+c<2m=4c+2+2\varepsilon$ gives
$r\le3c+2\varepsilon$, so $2dr\le6dc+4\varepsilon d\le10dc+10h+3d$. If $t\ge2$, take $k=t-2$ and
this $m$. Then $2k+2=2t-2\le d$, and $m\,d(k+2)=d(tm)\le dr+d+dc\le d+(d+1)r$. From
$r+1+c<(k+3)m$ we get $r-km\le3m-c-2=5c+1+3\varepsilon$, so
$2d(r\tm km)\le10dc+2d+6\varepsilon d\le10dc+10h+3d$.
\end{proof}

\begin{proposition}\label{prop:approx}
Let $n,d\in\N$ with $0<d$ and $d\le n$. Then there is $q\in\N$ with
\[
\Hp(n,d,q)\qquad\text{and}\qquad d\,(T\tm q)\le5r+2d ,
\]
where $r=r(n,d)$ and $T=T(n,d)$.
\end{proposition}

\begin{proof}
Since $r(d+1)\le n-d$ we have $d+(d+1)r\le n$.

Let $d\ge2$, and take $k$ and $m$ from \cref{lem:rounding}(a) for this $r$.
\Cref{prop:scaled}(iv) gives $\Hp\bigl(n,d,d+k\fl{n/(d(k+2))}\bigr)$. Since
$m\,d(k+2)\le d+(d+1)r\le n$ and $d(k+2)>0$, we have $m\le\fl{n/(d(k+2))}$, and
\cref{prop:ceiling}(b) gives $\Hp(n,d,q)$ for $q=d+km$. Then $T\tm q=(d+r)\tm(d+km)=r\tm km$, and
$d(r\tm km)=dr\tm d(km)\le5r+2d$ by the third condition of \cref{lem:rounding}(a).

Let $d=1$. Then $n\ge1$, and part (c) of \cref{thm:main} with $d=1$ gives $\Hp(n,1,T)$. We take
$q=T$; then $T\tm q=0$ and the inequality holds.
\end{proof}

With \cref{lem:rounding}(b) the same argument gives the following bound.

\begin{corollary}\label{cor:deficit-sharp}
Let $n,d\in\N$ with $1\le d\le n$, and put $r=r(n,d)$, $T=T(n,d)$ and $\Dopt=\Dopt(n,d)$. Then
$2d\,(T\tm\Dopt)\le10r+3d$.
\end{corollary}

\begin{proof}
If $d=1$, then $\Dopt=T$ by \cref{def:optimum}(d). Let $d\ge2$, and take $k$ and $m$ from
\cref{lem:rounding}(b) for this $r$. As in the proof of \cref{prop:approx}, $\Hp(n,d,d+km)$, so
$d+km\le\Dopt$ by \cref{def:optimum}(a), and $T\tm\Dopt\le(d+r)\tm(d+km)=r\tm km$. Hence
$2d(T\tm\Dopt)\le2d(r\tm km)\le10r+3d$.
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:main}] \path{R0070}, \path{Statements.LayerIntervals}, \path{Statements.Partitions}, \path{layer_intervals}, \path{thm_main}, \path{thm_upper}, \path{thm_exact_quadratic}, \path{thm_exact_small_degree}, \path{thm_linear}, \path{thm_approx}, \path{thm_sqrt}, in \path{B0029/Verify.lean}, \path{B0029/Statements/Main.lean}, \path{B0029/Main.lean}, \path{P0029/Theorems.lean}
\item[\cref{cor:uniform}] \path{cor_deficit}, \path{ratio_bounds}, \path{cor_ratio}, \path{cor_uniform}, in \path{P0029/Threshold.lean}
\item[\cref{def:partition}] \path{ResidueColoring.InInterval}, \path{Statements.Partitions}, \path{HasPartition}, \path{optimalQ}, \path{layer}, \path{upShadowIn}, in \path{B0029/ResidueColoring/IntervalFn.lean}, \path{B0029/Statements/Main.lean}, \path{B0029/Partition.lean}, \path{B0029/Bound.lean}, \path{B0029/Cover.lean}
\item[\cref{prop:ceiling}] \path{le_optimalQ}, \path{optimalQ}, \path{ResidueColoring.hasPartition_mono}, \path{HasPartition}, \path{layer_size}, \path{mem_upShadowIn}, \path{card_upShadowIn}, \path{cor_rigid}, \path{ceiling_identity}, in \path{B0029/Bound.lean}, \path{B0029/ResidueColoring/Linear.lean}, \path{B0029/Partition.lean}, \path{B0029/Cover.lean}, \path{P0029/Structure.lean}
\item[\cref{def:prefix}] \path{pre}, in \path{B0029/UpperEnd.lean}
\item[\cref{lem:prefix}] \path{pre_le}, \path{pre_step}, \path{pre_eq_add_card}, \path{pre_eq_of_agree}, \path{pre_lt_of_mem_sdiff}, \path{pre_add_lt_of_mem_sdiff}, in \path{B0029/UpperEnd.lean}, \path{B0029/Admissible.lean}
\item[\cref{def:rounded}] \path{scaledCount}, in \path{B0029/UpperEnd.lean}
\item[\cref{lem:rounded}] \path{scaledCount_mono}, \path{scaledCount_le}, \path{scaledCount_superadd}, \path{scaledCount_subadd}, \path{scaledCount_anti_den}, \path{scaledCount_succ_ge}, in \path{B0029/UpperEnd.lean}, \path{B0029/ScaledCount.lean}
\item[\cref{lem:strict}] \path{scaledCount_add_lt}, \path{scaledCount_lt_of_le}, in \path{B0029/ScaledCount.lean}
\item[\cref{def:upper-end}] \path{slack}, \path{extension}, \path{upperEnd}, in \path{B0029/UpperEnd.lean}
\item[\cref{prop:available}] \path{subset_upperEnd}, \path{upperEnd_subset_range}, \path{slack_add_scaledCount}, \path{slack_end}, \path{slack_succ_le}, \path{le_card_upperEnd}, \path{card_extension}, in \path{B0029/Cover.lean}, \path{B0029/UpperEnd.lean}, \path{P0029/Structure.lean}
\item[\cref{def:admissible}] \path{Admissible}, in \path{B0029/Admissible.lean}
\item[\cref{lem:comparability}] \path{false_of_mutual}, \path{subset_of_mutual}, \path{slack_add_scaledCount}, \path{scaledCount_add_lt}, \path{scaledCount_lt_of_le}, \path{scaledCount_anti_den}, in \path{B0029/Admissible.lean}, \path{B0029/Cover.lean}, \path{B0029/UpperEnd.lean}, \path{B0029/ScaledCount.lean}
\item[\cref{cor:packing}] \path{cor_packing}, in \path{P0029/Structure.lean}
\item[\cref{lem:saturation}] \path{exists_lower_of_tight}, \path{layer_size}, \path{mem_upShadowIn}, \path{card_upShadowIn}, \path{subset_of_mutual}, \path{subset_upperEnd}, \path{upperEnd_subset_range}, \path{le_card_upperEnd}, in \path{B0029/Cover.lean}, \path{B0029/UpperEnd.lean}
\item[\cref{def:selection}] \path{upperOf}, \path{IsLowerEnd}, \path{CardCondition}, in \path{B0029/Partition.lean}
\item[\cref{prop:criterion}] \path{subset_upperOf}, \path{IsLowerEnd.of_card_eq}, \path{CardCondition.admissible}, \path{CardCondition.eq_of_mutual}, \path{CardCondition.hasPartition}, \path{HasPartition}, \path{exists_lower_of_tight}, \path{subset_of_mutual}, \path{upperEnd_subset_range}, \path{le_card_upperEnd}, in \path{B0029/Partition.lean}, \path{B0029/Cover.lean}, \path{B0029/UpperEnd.lean}
\item[\cref{prop:targets}] \path{hasPartition_of_sq_le}, \path{cardCondition_optimalQ}, \path{hasPartition_optimalQ}, \path{hasPartition_optimalQ_of_le}, \path{hasPartition_sqrt}, \path{optimalQ}, \path{CardCondition}, \path{CardCondition.hasPartition}, in \path{B0029/Bound.lean}, \path{B0029/Partition.lean}
\item[\cref{cor:sqrt}] \path{hasPartition_sqrt_seven}, \path{sqrt_seven_isLeast}, \path{CardCondition.hasPartition}, \path{le_optimalQ}, \path{optimalQ}, in \path{P0029/Threshold.lean}, \path{B0029/Partition.lean}, \path{B0029/Bound.lean}
\item[\cref{cor:remainder}] \path{cardCondition_remainder_iff}, \path{cardCondition_remainder_bound}, \path{count_eq}, \path{cardCondition_of_remainder}, \path{cor_exact_remainder}, \path{cor_exact_remainder_shift}, \path{CardCondition}, in \path{P0029/Structure.lean}, \path{B0029/Partition.lean}
\item[\cref{def:automaton}] \path{Words.Tag}, \path{Words.literal}, \path{Words.Automaton}, \path{Words.push}, \path{Words.exits}, \path{Words.advance}, \path{Words.paths}, \path{Words.count}, \path{Words.weight}, in \path{B0029/Words/Automaton.lean}
\item[\cref{lem:runs}] \path{Words.count_zero}, \path{Words.count_succ}, \path{Words.count_perm}, in \path{B0029/Words/Automaton.lean}
\item[\cref{def:correct}] \path{Words.Step}, \path{Words.Safe}, \path{Words.Correct}, \path{Words.Sound}, in \path{B0029/Words/Sound.lean}
\item[\cref{lem:sound}] \path{Words.sound_push}, \path{Words.sound}, in \path{B0029/Words/Sound.lean}
\item[\cref{prop:conversion}] \path{Words.hasPartition_of_unique}, in \path{B0029/Words/Unique.lean}
\item[\cref{def:ordinary}] \path{Words.SubsetDFA}, \path{Words.StepValid}, \path{Words.Consistent}, \path{Words.UniqueRuns}, \path{Words.ConsistentMod}, \path{Words.Periodic}, in \path{B0029/Words/Unique.lean}, \path{B0029/Words/Periodic.lean}
\item[\cref{prop:counting}] \path{Words.UniqueRuns.count_eq}, \path{Words.UniqueRuns.unique}, \path{Words.hasPartition_of_certs}, \path{Words.Periodic.count_eq}, \path{Words.hasPartition_of_periodic}, in \path{B0029/Words/Unique.lean}, \path{B0029/Words/Periodic.lean}
\item[\cref{lem:finite}] \path{Words.One.acceptor}, \path{Words.One.dfa}, \path{Words.One.correct}, \path{Words.One.unique_runs}, \path{Words.Two.acceptor}, \path{Words.Two.dfa}, \path{Words.Two.correct}, \path{Words.Two.unique_runs}, \path{Words.Three.acceptor}, \path{Words.Three.dfa}, \path{Words.Three.residue}, \path{Words.Three.correct}, \path{Words.Three.periodic_runs}, in \path{B0029/Words/One.lean}, \path{B0029/Words/Two.lean}, \path{B0029/Words/Three/Data.lean}, \path{B0029/Words/Three.lean}
\item[\cref{lem:lifting}] \path{insertBoth}, \path{hasPartition_succ}, \path{hasPartition_succ_degree}, in \path{B0029/Words/Split.lean}
\item[\cref{def:schedule}] \path{ResidueColoring.ExtraSchedule}, \path{ResidueColoring.targetCard}, in \path{B0029/ResidueColoring/ExtraSchedule.lean}
\item[\cref{lem:schedule}] \path{ResidueColoring.targetCard_bound}, \path{ResidueColoring.targetCard_pair}, \path{ResidueColoring.scaledCount_le_of_le}, \path{ResidueColoring.scaledCount_le_add}, in \path{B0029/ResidueColoring/ExtraSchedule.lean}
\item[\cref{lem:varying}] \path{ResidueColoring.scaledCount_extra_lt}, in \path{B0029/ResidueColoring/ExtraSchedule.lean}
\item[\cref{def:colour-upper}] \path{ResidueColoring.upperEndAt}, \path{ResidueColoring.targetCard}, \path{upperOf}, in \path{B0029/ResidueColoring/ExtraSchedule.lean}, \path{B0029/Partition.lean}
\item[\cref{prop:colour-comparability}] \path{ResidueColoring.subset_upperEndAt}, \path{ResidueColoring.upperEndAt_subset_range}, \path{ResidueColoring.le_card_upperEndAt}, \path{ResidueColoring.admissible_targetCard}, \path{ResidueColoring.false_of_mutual_lt}, \path{ResidueColoring.subset_of_mutual_upperEndAt}, in \path{B0029/ResidueColoring/Order.lean}
\item[\cref{def:colour-selection}] \path{ResidueColoring.colorPreimage}, \path{ResidueColoring.StrictlyBelow}, \path{ResidueColoring.IsColorLowerEnd}, in \path{B0029/ResidueColoring/Stable.lean}
\item[\cref{lem:colour-selection}] \path{ResidueColoring.card_le_card_colorPreimage}, \path{ResidueColoring.exists_isColorLowerEnd}, \path{ResidueColoring.eq_of_mutual_upperEndAt}, in \path{B0029/ResidueColoring/Stable.lean}
\item[\cref{def:determined}] \path{ResidueColoring.SameSelection}, \path{ResidueColoring.DeterminedBy}, in \path{B0029/ResidueColoring/Stable.lean}
\item[\cref{lem:few-classes}] \path{ResidueColoring.exists_determinedBy}, in \path{B0029/ResidueColoring/Stable.lean}
\item[\cref{def:interval-fn}] \path{ResidueColoring.IsIntervalFn}, \path{ResidueColoring.InInterval}, in \path{B0029/ResidueColoring/IntervalFn.lean}
\item[\cref{lem:local}] \path{ResidueColoring.exists_isIntervalFn_range}, \path{ResidueColoring.exists_isIntervalFn}, \path{Words.One.hasPartition_one}, in \path{B0029/ResidueColoring/IntervalFn.lean}, \path{B0029/Words/One.lean}
\item[\cref{def:colouring}] \path{ResidueColoring.colorClass}, \path{ResidueColoring.Coloring}, \path{ResidueColoring.combine}, \path{ResidueColoring.Coloring.Assigned}, \path{ResidueColoring.Coloring.piece}, \path{ResidueColoring.Coloring.interval}, in \path{B0029/ResidueColoring/Coloring.lean}
\item[\cref{prop:stability}] \path{ResidueColoring.colorClass_mono}, \path{ResidueColoring.colorClass_nonempty}, \path{ResidueColoring.subset_iff_colorClass}, \path{ResidueColoring.colorClass_combine}, \path{ResidueColoring.Coloring.Assigned.inside}, \path{ResidueColoring.Coloring.valid}, \path{ResidueColoring.Coloring.colorClass_interval}, \path{ResidueColoring.Coloring.interval_contains}, \path{ResidueColoring.Coloring.assigned_of_inInterval}, \path{ResidueColoring.Coloring.le_card_interval_fst}, \path{ResidueColoring.Coloring.interval_eq}, \path{ResidueColoring.Coloring.hasPartition}, in \path{B0029/ResidueColoring/Coloring.lean}, \path{B0029/ResidueColoring/Partition.lean}
\item[\cref{prop:two-estimates}] \path{ResidueColoring.arith_bound}, \path{ResidueColoring.Coloring.card_mul_le_sum}, \path{ResidueColoring.Coloring.le_card_interval_snd}, \path{ResidueColoring.Coloring.hasPartition}, \path{ResidueColoring.le_card_colorClass_mod}, \path{ResidueColoring.coloring_nonempty}, in \path{B0029/ResidueColoring/Card.lean}, \path{B0029/ResidueColoring/Partition.lean}, \path{B0029/ResidueColoring/Linear.lean}
\item[\cref{cor:two-bound}] \path{twoBound}, \path{need_iff_max}, \path{need_iff_le_twoBound}, \path{le_card_interval_twoBound}, \path{hasPartition_twoBound}, \path{ResidueColoring.Coloring.le_card_interval_snd}, \path{ResidueColoring.Coloring.hasPartition}, in \path{P0029/Estimates.lean}, \path{B0029/ResidueColoring/Card.lean}, \path{B0029/ResidueColoring/Partition.lean}
\item[\cref{def:base-schedule}] \path{ResidueColoring.baseModulus}, \path{ResidueColoring.baseExtra}, \path{ResidueColoring.baseSchedule}, in \path{B0029/ResidueColoring/ExtraSchedule.lean}
\item[\cref{lem:base}] \path{ResidueColoring.baseModulus_ge}, \path{ResidueColoring.baseExtra_bound}, \path{ResidueColoring.baseSchedule}, \path{ResidueColoring.hasPartition_of_mul_le}, in \path{B0029/ResidueColoring/ExtraSchedule.lean}, \path{B0029/ResidueColoring/Linear.lean}
\item[\cref{def:linear-q}] \path{ResidueColoring.linearQ}, in \path{B0029/ResidueColoring/Linear.lean}
\item[\cref{prop:rounded}] \path{ResidueColoring.hasPartition_linearQ}, \path{ResidueColoring.le_linearQ}, \path{ResidueColoring.hasPartition_div}, in \path{B0029/ResidueColoring/Linear.lean}, \path{B0029/ResidueColoring/Uniform.lean}
\item[\cref{cor:base-modulus}] \path{baseExtra_schedule_iff}, \path{linearQ_baseModulus}, \path{ResidueColoring.baseModulus_ge}, in \path{P0029/Estimates.lean}, \path{B0029/ResidueColoring/ExtraSchedule.lean}
\item[\cref{def:scaled-schedule}] \path{ResidueColoring.scaledExtra}, \path{ResidueColoring.scaledSchedule}, in \path{B0029/ResidueColoring/Scaled.lean}
\item[\cref{prop:scaled}] \path{ResidueColoring.scaledExtra}, \path{ResidueColoring.scaledExtra_bound}, \path{ResidueColoring.scaledExtra_bound_of_eq}, \path{ResidueColoring.scaledSchedule}, \path{ResidueColoring.hasPartition_scaled}, in \path{B0029/ResidueColoring/Scaled.lean}
\item[\cref{cor:scaled-moduli}] \path{scaled_schedule_pred}, \path{scaled_schedule_odd}, \path{scaledExtra_parts}, \path{scaledExtra_parts_of_eq}, \path{ResidueColoring.scaledExtra}, in \path{P0029/Estimates.lean}, \path{B0029/ResidueColoring/Scaled.lean}
\item[\cref{lem:rounding}] \path{exists_rounding}, \path{exists_params_sharp}, \path{ResidueColoring.exists_params}, in \path{P0029/Estimates.lean}, \path{B0029/ResidueColoring/Approx.lean}
\item[\cref{prop:approx}] \path{ResidueColoring.approximation}, in \path{B0029/ResidueColoring/Approx.lean}
\item[\cref{cor:deficit-sharp}] \path{cor_deficit_sharp}, \path{exists_params_sharp}, \path{ResidueColoring.hasPartition_scaled}, in \path{P0029/Threshold.lean}, \path{P0029/Estimates.lean}, \path{B0029/ResidueColoring/Scaled.lean}
\end{itemize}
\end{small}